\documentclass[11pt,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=440pt,textheight=615pt,hcentering,headheight=11pt,headsep=18pt,footskip=25pt]{geometry}
\usepackage{amssymb,mathtools,needspace}
\usepackage[bookmarksnumbered=true,hidelinks,
  pdfauthor={Masa Fuji},
  pdftitle={On the Solidity of the Group von Neumann Algebra of SL3(Z)},
  pdfsubject={Revision 9. Proposed proof for independent review}]{hyperref}
\usepackage{bookmark}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks[2]
\newcommand{\paperref}[1]{\hyperlink{bib:#1}{#1}}
\newcommand{\proofmark}[2]{\pdfbookmark[2]{#1}{#2}}

\title[On the Solidity of $L(\mathrm{SL}_3(\mathbb{Z}))$]
  {On the Solidity of the Group\\ von Neumann Algebra of $\mathrm{SL}_3(\mathbb{Z})$}
\author[Masa Fuji]{\NoCaseChange{Masa Fuji}}
\date{19 December 2026 (Revision 9; for independent review)}
\begin{document}
\begin{abstract}
We propose a proof that the group von Neumann algebra of
$\mathrm{SL}_3(\mathbb{Z})$ is solid.
Starting from a putative counterexample, we average Walsh characters
to obtain a vector central for a relative commutant. Its spectral measure gives positive mass
to a boundary stratum consisting of projective rank-two matrices.
A count along free endpoint orbits gives nonatomic conditional laws
of the image plane given the kernel line and conversely. We propose
a geometric criterion that turns these two laws into weak containment
in the regular representation of $\Gamma\times\Gamma$.

The argument first removes the part admitting an equivariant field
of flag probabilities. On the remainder, rescaling at logarithmically
distributed radii yields local volume estimates. Over a single endpoint pair,
the conditional law of the projective isomorphism from the quotient
to the image plane can have both atoms and a nonatomic part. On the atomic
part we construct equivariant complements and count returns in an
enlarged space. On the nonatomic part we estimate overlap in the
seven-dimensional stratum. Both estimates are applied to varying
test vectors and a fixed spectral projection.

\end{abstract}
\maketitle

\section*{Introduction}
The notion of solidity for von Neumann algebras was introduced by
Narutaka Ozawa in his paper
\emph{Solid von Neumann algebras} [\paperref{Oz04}].
In that paper, Ozawa proved solidity for the group von Neumann algebras
of hyperbolic groups. In the finite setting, solidity means that the
relative commutant of any diffuse unital von Neumann subalgebra is amenable.

\medskip
\noindent\textbf{Main theorem (proposed).}
\emph{The group von Neumann algebra $L(\mathrm{SL}_3(\mathbb{Z}))$ is solid.}

For $\Gamma=\mathrm{SL}_3(\mathbb Z)$ we study the question
posed in [\paperref{P}, p.~9]. The proposed conclusion is that for every diffuse
unital von Neumann subalgebra $D_0\subset L\Gamma$,
\[
              D_0'\cap L\Gamma\ \text{is amenable}.
\]

\noindent\textbf{Status.}
This is a proposed argument for independent review. In particular,
the limit arguments in Sections~\ref{sec:scenery} and~\ref{sec:jets}
require independent verification. No claim of priority is made.

\noindent\textbf{Reading guide.}
The proof of Theorem~\ref{thm:geometry} begins on
page~\pageref{sec:end}. Its application uses only the direct
estimate \eqref{eq:atom-count} and the reduction in the first four
sections. Appendix~\ref{app:strong} proves stronger projection and
trace identities separately.

\medskip
\noindent\textbf{AI disclosure.}
OpenAI's ChatGPT (GPT-6.3 Astra) was used extensively to develop the proposed proof,
generate mathematical arguments, and draft and edit this manuscript.
The author selected the research problem and directed the successive
revisions. The proposed proof has not yet been independently verified.
Independent verification by specialists in operator algebras is welcomed,
particularly concerning the arguments in Sections 5 and 6.

\clearpage
\section{Reduction and the coefficient obstruction}\label{sec:start}
Write $\Gamma=\mathrm{SL}_3(\mathbb Z)$, $\Lambda=\Gamma\times\Gamma$
and $M=L\Gamma$ with canonical trace $\tau$. On $L^2(M,\tau)=\ell^2\Gamma$
the left-right action is $(g,h)\eta=\lambda_g\eta\lambda_h^*$.
Inner products are linear in the first variable. A representation of a
discrete group is \emph{weakly regular} if it is weakly contained in the
left regular representation, equivalently if the regular norm bounds
its operator norm on every group polynomial [\paperref{dH}, Theorem~7].

\paragraph{Reduction to a commutant with no amenable summand.}
Solidity means that $D_0'\cap M$ is amenable for every diffuse unital
von Neumann subalgebra $D_0\subset M$. Suppose this fails and take a
maximal abelian subalgebra $A_0$ of such a $D_0$. It is diffuse, since
a minimal projection $r$ of $A_0$ would give
$rD_0r\subset A_0'\cap D_0=A_0$ and hence $rD_0r=\mathbb Cr$.
Then $Q_0=A_0'\cap M$ is nonamenable. Indeed, $D_0'\cap M$ is an
expected subalgebra of $Q_0$. Here and below we use trace-preserving
expectations in finite tracial inclusions and permanence of amenability
under expected subalgebras [\paperref{AP}, Theorem~9.1.2 and Chapter~10].

Take a maximal orthogonal family of nonzero central projections of $Q_0$
with amenable summands. The family is countable by finiteness of the
faithful trace, and the direct sum is amenable. The complement $z$ of
their sum is nonzero and $Q_0z$ has no nonzero amenable direct summand.
Since $A_0\subset Z(Q_0)$, the map $a\mapsto az$ is a normal
$*$-homomorphism on $A_0$. Its kernel is generated by a projection
of $A_0$, so its image is diffuse even if $z\notin A_0$. Choose an integer
$k$ with $1/k\le\tau(z)$ and a projection $p\in A_0z$ with
$\tau(p)=1/k$. We have $p\in Z(Q_0)$ and
$(A_0p)'\cap pMp=pQ_0p$, since $[x,ap]=[x,a]$ for $x\in pMp$ and
$a\in A_0$.

An element of $\Gamma$ with finite conjugacy class commutes with a
nonzero power of each elementary unipotent, hence with every
off-diagonal matrix unit. It is scalar and therefore $I$. Thus $M$
is a $\mathrm{II}_1$ factor. Complete $p$ to matrix units and identify
$M$ with $M_k(pMp)$. Repeating the same entry on the diagonal gives
\[
 A=\{\operatorname{diag}(a,\ldots,a):a\in A_0p\},\qquad
 Q=A'\cap M=M_k(pQ_0p).
\]
Here $A$ is diffuse abelian and unital. Any nonzero amenable direct
summand of $Q$ would have a $(1,1)$ corner giving such a summand of
$pQ_0p$. This proves the reduction.

\paragraph{Group inputs and conventions.}
The action of $\Gamma$ on complete real flags is topologically amenable
[\paperref{BIP}, proof of Proposition~6.3], so $\Gamma$ is exact. We will also
use Ozawa's solidity theorem for
$L(\mathbb Z^2\rtimes\mathrm{SL}_2(\mathbb Z))$ [\paperref{O}].
For any unitary representation $D$ of $\Lambda$ and any
$x=\sum_g a_g\lambda_g\in\mathbb C\Gamma$, write
\[
 L_0(x)=\sum_g a_g D(g,1),\qquad R_0(x)=\sum_g a_g D(1,g^{-1}).
\]
The two ranges commute and $R_0(xy)=R_0(y)R_0(x)$.

\Needspace{7\baselineskip}
\proofmark{Lemma 1.1. Coefficient obstruction}{mark:lem:obstruction}
\begin{lemma}[Coefficient obstruction]\label{lem:obstruction}
Let $Q\subset M$ be a unital von Neumann subalgebra with no nonzero
amenable direct summand. Suppose a unit vector $\eta_0$ in $D$ satisfies
\[
 \max\{\|L_0(x)\eta_0\|,\|R_0(x)\eta_0\|\}
     \le \sqrt C\,\|x\|_2\qquad(x\in\mathbb C\Gamma)
\]
for some finite $C$, and the two resulting $L^2$-continuous orbit maps
agree on $Q$. Then $\eta_0$ is orthogonal to every closed invariant
subspace on which $D$ is weakly regular.
\end{lemma}
\begin{proof}
\emph{Projection and centrality.}
Let $E$ project onto such a subspace, assume
$t=\|E\eta_0\|^2>0$ and set $\eta=t^{-1/2}E\eta_0$.
Invariance under the group and its inverses gives $E\in D(\Lambda)'$.
For $x\in\mathbb C\Gamma$ and for group polynomials $x_i\to q\in Q$ in
$L^2$, we have
\[
 \begin{aligned}
 \max\{\|L_0(x)\eta\|,\|R_0(x)\eta\|\}&\le \sqrt{C/t}\,\|x\|_2,\\
 (L_0(x_i)-R_0(x_i))\eta
   &=t^{-1/2}E(L_0(x_i)-R_0(x_i))\eta_0\longrightarrow0 .
 \end{aligned}\tag{B}\label{eq:projected-centrality}
\]
The approximants may lie outside $Q$. Only the orbit maps are extended
here, so no normal action of $M$ on the ambient space is required.

\emph{Extension of the coefficient.}
Put $B=C_r^*\Gamma$. The identification
\[
 C_r^*\Lambda\simeq B\otimes_{\min} B^{\mathrm{op}},\qquad
 \lambda_\Lambda(g,h)\mapsto\lambda_g\otimes(\lambda_h^*)^{\mathrm{op}}
\]
uses inversion of the basis index on the right regular copy.
Weak containment on the range of $E$ makes the coefficient of $\eta$
a state $\varphi$ on this minimal tensor product. Both marginals are
dominated by $(C/t)\tau$ by \eqref{eq:projected-centrality} and norm
density, using $\tau(xx^*)=\tau(x^*x)$ for the right action.

We use the property~C inclusion for the exact reduced algebras, as
in [\paperref{BIP}, proof of Theorem~5.6, pp.~26--27 of the 2018 manuscript],
\[
 B^{**}\otimes_{\min}(B^{\mathrm{op}})^{**}
       \ \hookrightarrow\ (B\otimes_{\min}B^{\mathrm{op}})^{**}.
\]
Restrict the normal bidual extension of $\varphi$ to the left-hand side
and denote the resulting state by $\theta$. The canonical embeddings
of each leg into the bidual on the right are normal. Consider the
normal quotient maps induced by the regular representations,
\[
 \pi_L:B^{**}\longrightarrow M,\qquad
 \pi_R:(B^{\mathrm{op}})^{**}\longrightarrow M^{\mathrm{op}}.
\]
Let $z_L,z_R$ be the central projections complementary to the units
of their kernels. These maps identify the corresponding summands
with $M$ and $M^{\mathrm{op}}$. The normal extensions of the traces
on the two reduced algebras are $\tau\circ\pi_L$ and
$\tau^{\mathrm{op}}\circ\pi_R$, respectively. The marginal bounds give
\[
 0\le\theta(1-(z_L\otimes z_R))
 \le\theta((1-z_L)\otimes1)+\theta(1\otimes(1-z_R))=0 .
\]
By Cauchy--Schwarz, compression by $z_L\otimes z_R$ preserves all
values of $\theta$. Restricting to that corner gives a state
$\widetilde\varphi$ on $M\otimes_{\min}M^{\mathrm{op}}$ extending
$\varphi$, with normal marginals still bounded by $(C/t)\tau$.
It is separately normal, as each positive slice is bounded by a
multiple of the corresponding marginal.

\emph{The trace and its support.}
Let $\mathsf L,\mathsf R,\Omega$ be the left action, right antiaction
and cyclic vector in the GNS representation of $\widetilde\varphi$.
For $x_i$ as above,
\[
 \|(\mathsf L(q)-\mathsf R(q))\Omega\|
 \le 2\sqrt{C/t}\,\|q-x_i\|_2
       +\|(L_0(x_i)-R_0(x_i))\eta\|\longrightarrow0 .
\]
The last norm is computed on the group algebra, where the states
agree. Put $\psi(a)=\langle\mathsf L(a)\Omega,\Omega\rangle$ for $a\in Q$.
For $a,b\in Q$ we obtain
\[
 \psi(ab)=\widetilde\varphi(a\otimes b^{\mathrm{op}})
 =\langle\mathsf L(a)\Omega,\mathsf R(b^*)\Omega\rangle
 =\langle\mathsf L(a)\Omega,\mathsf L(b^*)\Omega\rangle=\psi(ba).
\]
Thus $\psi$ is a normal tracial state. Its support $s$ is nonzero and
central by unitary invariance. On $N=Qs$ it is faithful, and
$\widetilde\varphi(s\otimes s^{\mathrm{op}})=1$.

\emph{An expectation onto the supported summand.}
Restrict the state to $N\otimes_{\min}N^{\mathrm{op}}$. The GNS map
$[a\otimes b^{\mathrm{op}}]\mapsto\widehat{ab}$ is unitary onto
$H_N=L^2(N,\psi)$, since its range is dense and
$\psi(c^*ab d^*)=\psi(d^*c^*ab)$. Hence left and right multiplication
$L_N(a)R_N(b)$ define a representation of the minimal tensor product.
Identify $N$ with its left copy in $B(H_N)$. By Arveson's extension
theorem this representation extends to a unital completely positive map
$\Phi:B(H_N)\otimes_{\min}N^{\mathrm{op}}\to B(H_N)$.
The second leg belongs to the multiplicative domain, giving
\[
 \Phi(T\otimes1)R_N(b)=\Phi(T\otimes b^{\mathrm{op}})
                     =R_N(b)\Phi(T\otimes1).
\]
Thus $T\mapsto\Phi(T\otimes1)$ takes values in $R_N(N)'=L_N(N)$
and fixes $L_N(N)$ pointwise. It is a conditional expectation, with
no normality requirement. Hence $Qs$ is injective and therefore
amenable [\paperref{AP}, Chapter~10], a contradiction.
\end{proof}

The proof also gives a bound for arbitrary $Q$. If $p_{\rm am}$ is the
unit of its largest amenable direct summand, then $s\le p_{\rm am}$
whenever $t>0$. Consequently
$t=t\psi(s)\le C\tau(s)\le C\tau(p_{\rm am})$.
This explains the central cut in the reduction.

\Needspace{10\baselineskip}
\section{Walsh averages and the rank-two wall}\label{sec:pvm}

Let $H=L^2(M,\tau)=\ell^2\Gamma$. Write $L(x),R(x)$ for multiplication on the left and right, so
$R(x)R(y)=R(yx)$. Put $J\widehat x=\widehat{x^*}$ and
$\rho_g=R(\lambda_g^*)$. Keep $A$ and $Q=A'\cap M$ from
Section~\ref{sec:start}.

\paragraph{The compactification.}
Let $\mathcal Z$ be the closure of the image of
$k\mapsto([k],[k^{-1}])$ in the product of two real projective matrix
spaces. The map is injective since a real scalar with cube one is one. The action
of $\Lambda$ on $\mathcal Z$ is
\[
 (g,h)([Z],[Z'])=([gZh^{-1}],[hZ'g^{-1}]).
\]
For any sequence leaving finite subsets of $\Gamma$, both the matrices
and their inverses tend to infinity in norm by integrality.
Divide each by its own norm and take subsequential limits $Z,Z'$.
Both have norm one and determinant zero, and $ZZ'=Z'Z=0$.
Thus the group points are isolated, and the boundary splits into
three invariant Borel sets $W,W^-,W_{11}$ of rank pairs
$(2,1),(1,2),(1,1)$, respectively. On $W$ put
\[
 X=\operatorname{im}Z\in\mathcal X,\qquad
 Y=\ker Z\in\mathcal Y ,
\]
where $\mathcal X$ and $\mathcal Y$ are the spaces of planes and lines
in $\mathbb R^3$. Both are projective planes, with the dual action on
$\mathcal X$. The endpoints are continuous on $W$ and transform as
$(gX,hY)$.

\paragraph{Absorption on flags.}\label{par:flagabs}
Let $\mathcal F$ be the space of complete real flags.
Suppose a unitary representation $D$ of $\Lambda$ has a covariant
projection-valued measure $P$ of total mass $I$ on a space of points
$z$, with an equivariant measurable probability kernel $K_z$ on
$\mathcal F\times\mathcal F$. Equivariance may hold off a $P$-null
set. We prove the weak containment used below and in
Lemma~\ref{lem:noflag}.

Topological amenability of the flag action
[\paperref{BIP}, proof of Proposition~6.3] gives continuous probability maps
$a_i:\mathcal F\to\operatorname{Prob}(\Gamma)$ with
$\sup_F\|a_i(gF)-g_*a_i(F)\|_1\to0$ for each $g$. Put
\[
 m_i(z)=\int a_i(F)\otimes a_i(F')\,dK_z(F,F').
\]
For $s=(g,h)$ the error
$\epsilon_i(s)=\operatorname*{ess\,sup}_z
\|m_i(sz)-s_*m_i(z)\|_1$, taken modulo $P$-null sets, tends to zero.
Indeed the error for a product is bounded by the sum of the errors for
$g,h$. This allows arbitrary dependence between the flags.

Write $P(f)=\int f\,dP$. Since the masses sum to one,
$B_i\eta=(P(\sqrt{m_i(\cdot)(k)})\eta)_{k\in\Lambda}$ is an isometry.
Covariance $D_sP(f)D_s^*=P(f\circ s^{-1})$ and
$(\sqrt a-\sqrt b)^2\le |a-b|$ give
\[
 \|(D_s\otimes\lambda_\Lambda(s))B_i-B_iD_s\|^2
 \le \epsilon_i(s).
\]
The unitary $(\eta_k)_k\mapsto(D_{k^{-1}}\eta_k)_k$ conjugates
$D\otimes\lambda_\Lambda$ to $1\otimes\lambda_\Lambda$.
For $f\in\mathbb C\Lambda$ it follows that
$\|D(f)\|\le\|\lambda_\Lambda(f)\|+\sum_s |f(s)|\sqrt{\epsilon_i(s)}$.
Taking the limit proves $D\prec\lambda_\Lambda$ without a separability
assumption. On $W_{11}$ we can take point masses at the flag pairs
\[
 (\operatorname{im} Z\subset\ker Z'),\qquad
 (\operatorname{im} Z'\subset\ker Z).
\]
The zero products give the inclusions, and the two flags transform
by $g$ and $h$, respectively.

\paragraph{The averaged vector.}
Since $A$ is diffuse abelian with separable predual, identify it
trace-preservingly with $L^\infty((\mathbb Z/2)^{\mathbb N})$ for Haar
probability. The group $F_n$ of Walsh characters of the first $n$
coordinates consists of $N_n=2^n$ self-adjoint unitaries, orthonormal
in $H$. Their union generates $A$. For a free ultrafilter $\omega$
take the Hilbert space ultraproduct and unit vector
\[
 \mathcal D=\prod_\omega\bigoplus_{u\in F_n}H,\qquad
 \xi=\left(N_n^{-1/2}\bigoplus_{u\in F_n}\widehat u\right)_\omega.
\]
Write $\pi$ for the componentwise representation of $B(H)$ on
$\mathcal D$ and put $D(g,h)=\pi(L(\lambda_g)\rho_h)$.
For $f\in C(\mathcal Z)$ let $M_f$ be multiplication by $f|_\Gamma$
on $\ell^2\Gamma$. Define the spectral measure $P$ on $\mathcal D$ by
\[
 \pi(M_f)=\int_{\mathcal Z} f\,dP,\qquad
 \alpha(E)=\|P(E)\xi\|^2 .
\]
The representation is unital, so $P(\mathcal Z)=I$. Covariance
on continuous functions gives $D_sP(E)D_s^*=P(sE)$ for Borel $E$
by uniqueness. All Borel projections are taken by spectral calculus
\emph{after} representing the continuous functions. In general
$P(E)$ differs from the componentwise action of $1_E|_\Gamma$.

\Needspace{7\baselineskip}
\proofmark{Lemma 2.1. The wall and the Walsh family}{mark:lem:walsh}
\begin{lemma}[The wall and the Walsh family]\label{lem:walsh}
The vector $\xi$ is $Q$-central with tracial marginals, and
$\alpha(W)=1/2$. The maps $U\widehat x=\pi(L(x))\xi$ and
$V\widehat x=\pi(R(x))\xi$ extend to isometries $H\to\mathcal D$
agreeing on $L^2(Q)$. For every Borel set $E\subset\mathcal Z$
and every $w\in\bigcup_n F_n$,
\[
 \|P(E)U\widehat w\|^2=\|P(E)V\widehat w\|^2=\alpha(E).
 \tag{F}\label{eq:walsh}
\]
\end{lemma}
\begin{proof}
For $x\in M$ the two maps have entries $N_n^{-1/2}\widehat{xu}$
and $N_n^{-1/2}\widehat{ux}$. Each label $u$ is unitary and commutes
with $Q$, so the two marginal states are $\tau$ and the isometries
agree on $L^2(Q)$. In particular these formulas give exactly the
$L^2$-extensions of the orbit maps in Lemma~\ref{lem:obstruction}.

The indicator of any single group point $k$ is continuous. Thus
Bessel's inequality gives
\[
 \alpha(\{k\})
 =\lim_\omega N_n^{-1}\sum_{u\in F_n}
       |\langle\widehat u,\delta_k\rangle|^2
 \le\lim_\omega N_n^{-1}=0 .
\]
Countable additivity gives $P(\Gamma)\xi=0$, whereas multiplication by
$1_\Gamma|_\Gamma$ acts as $I$ at every stage. On
$P(W_{11})\mathcal D$ we have weak containment by
\hyperref[par:flagabs]{flag absorption}. Applying
Lemma~\ref{lem:obstruction} to $\xi$ gives $\alpha(W_{11})=0$.

Let $\mathcal J$ be componentwise $J$ and set
$\iota([Z],[Z'])=([Z'],[Z])$. Then $\mathcal J\xi=\xi$, since all
labels are self-adjoint. Inversion of the Fourier index gives
$\mathcal J P(f)\mathcal J=P(\overline f\circ\iota)$ for continuous
$f$, hence $\mathcal J P(E)\mathcal J=P(\iota E)$ for every Borel
$E$. As $\iota W=W^-$, the two walls each have mass $1/2$.
In particular $P(W)+P(W^-)$ fixes $\xi$ and, by group invariance,
also $U(H)$ and $V(H)$, since $U\delta_g=D(g,1)\xi$ and
$V\delta_g=D(1,g^{-1})\xi$. This uses no rank-two criterion.

For fixed $w$, permute the labels by $u\mapsto wu$ at all sufficiently
large stages and use the identity at the other stages. The resulting
ultraproduct unitary $W_w$ commutes with $\pi(B(H))$ and hence with
every $P(E)$. The entries above give
\[
 W_w U\widehat x=U\widehat{xw},\qquad
 W_w V\widehat x=V\widehat{wx}.
\]
In particular $W_w\xi=U\widehat w=V\widehat w$, proving
\eqref{eq:walsh} on the fixed ultraproduct space.
\end{proof}

\paragraph{Positive endpoint measures.}
Put $e=P(W)$, $\zeta=\sqrt2\,e\xi$ and $\nu=2\alpha|_W$.
Thus $\nu$ is the spectral probability of $\zeta$. Set
$P_X(B)=P(\{z\in W:X(z)\in B\})$ and define $P_Y(C)$ similarly.
On $H$ form the positive operator-valued measures
\[
 T_\circ(B)=U^*P_X(B)U,\qquad S_\circ(C)=JV^*P_Y(C)VJ .
\]
Their total operators are at most $I$ and their scalar measures at
$\widehat1$ are $\nu_X/2$ and $\nu_Y/2$. The intertwining identities
\[
 UL(\lambda_g)=D(g,1)U,\qquad V\rho_h=D(1,h)V,\qquad
 J\rho_hJ=L(\lambda_h)
\]
give covariance of both measures for the left regular action.
No projection property of the compressions is required.

We prove that both measures take values in $R(Q)'$. For $q\in Q$ take
$q_i\in\mathbb C\Gamma$ with $\|q_i-q\|_2\to0$. For $x\in M$,
\[
 \begin{aligned}
 \pi(R(q_i))U\widehat x&=\pi(L(x))V\widehat{q_i}\longrightarrow
       \pi(L(x))U\widehat q=U\widehat{xq},\\
 \pi(L(q_i))V\widehat x&=\pi(R(x))U\widehat{q_i}\longrightarrow
       \pi(R(x))V\widehat q=V\widehat{qx}.
 \end{aligned}
\]
Both errors are bounded by $\|x\|_\infty\|q_i-q\|_2$ and the same
bounds hold with adjoints. As the right group action fixes $X$,
$P_X(B)$ commutes with $\pi(R(q_i))$. Hence, for $x,y\in M$,
\[
 \begin{aligned}
 \langle T_\circ(B)R(q)\widehat x,\widehat y\rangle
 &=\lim_i\langle P_X(B)\pi(R(q_i))U\widehat x,U\widehat y\rangle\\
 &=\lim_i\langle P_X(B)U\widehat x,\pi(R(q_i^*))U\widehat y\rangle\\
 &=\langle T_\circ(B)\widehat x,R(q^*)\widehat y\rangle .
 \end{aligned}
\]
Density gives the first commutation assertion. Using the second limit
and the left group action, which fixes $Y$, gives
$V^*P_Y(C)V\in L(Q)'$. Since $JL(Q)J=R(Q)$ this proves the assertion
for $S_\circ$ as well. Only the displayed vector limits were used.
We do not assume that $\pi$ is normal on $B(H)$.

\Needspace{10\baselineskip}
\section{Essential freeness and direct counting}\label{sec:atoms}

Let $P_0$ denote either $T_\circ$ or $S_\circ$. We use positivity,
total mass bounded by $I$, commutation with $R(Q)$ and covariance
$L(\lambda_g)P_0(B)L(\lambda_g)^*=P_0(gB)$. Recall that
$A\subset Z(Q)$ is diffuse and $Q$ has no nonzero amenable direct
summand.

\Needspace{7\baselineskip}
\proofmark{Lemma 3.1. Essential freeness}{mark:lem:endpoint-subspaces}
\begin{lemma}[Essential freeness]\label{lem:endpoint-subspaces}
For either $P_0$, every proper projective subspace $D$ satisfies
$P_0(D)=0$. In particular the action on the corresponding endpoint
space is free off a single $P_0$-null set.
\end{lemma}
\begin{proof}
First treat all points $D$, then all projective lines $D$.
In the second step distinct translates of $D$ have $P_0$-null
intersections by the first step. In both steps we may therefore
disjointize any finite family of distinct translates by removing
earlier translates without changing their operators. Positivity and
additivity imply that the sum of these operators is at most $I$.
We make no assumption of operator orthogonality.

\medskip\noindent{\textbf{Stabilizers.}}
Let $H_D=\{g\in\Gamma:gD=D\}$. Taking the annihilator of the underlying
plane in the case of a projective line, we see that $H_D$ is the
stabilizer of a real line $\ell$ in the original or inverse transpose
representation. The smallest rational subspace $W_0$ containing $\ell$
is the intersection of the kernels of rational linear forms vanishing
on $\ell$. It is preserved by $H_D$.

If $\dim W_0=3$, the character recording the scalar action on $\ell$
is injective. Indeed, the fixed space of any element in its kernel
is rational and contains $\ell$, hence is the whole space. Thus
$H_D$ is abelian. If $\dim W_0=2$, the group preserves the complete
flag $\ell\subset W_0$, hence is triangular in a real basis and
solvable. In either case set $H_0=H_D$, which is amenable.

If $\dim W_0=1$, let $H_0$ be the stabilizer of a primitive integral
generator of $\ell$. Its index in $H_D$ is at most two, since a primitive generator
is unique up to sign. Extending the generator to a unimodular basis
shows that $H_0$ is conjugate to one of
\[
 P_+=\left\{\begin{pmatrix}B&u\\0&1\end{pmatrix}:
 B\in\mathrm{SL}_2(\mathbb Z),\ u\in\mathbb Z^2\right\},\qquad
 P_-=\{g^{-\mathsf T}:g\in P_+\}.
\]
Here $P_-$ fixes the third standard vector and $P_+$ the third standard
covector. Ozawa's theorem [\paperref{O}, pp.~557, 560] gives solidity of
$L(P_+)$ for $P_+\simeq\mathbb Z^2\rtimes\mathrm{SL}_2(\mathbb Z)$,
hence also of $L(P_-)$ by the inverse transpose automorphism.
We only use solidity for this subgroup $H_0$.

\medskip\noindent{\textbf{A finite projection in the commutant.}}
Put $T=P_0(D)$. By covariance $T$ belongs to the commutant of the
left action of $H_0$. Each orbit $H_0g$ gives one copy of the left
regular $H_0$-module. Thus this commutant is
\[
 \mathcal C=\lambda(H_0)'\simeq
 L(H_0)^{\mathrm{op}}\ \bar\otimes\ B(\ell^2(H_0\backslash\Gamma)).
\]
Use the product $\operatorname{Tr}_{\mathcal C}$ of the group trace
and the ordinary trace on the second factor. Since
$g_1^{-1}D=g_2^{-1}D$ precisely when $H_Dg_1=H_Dg_2$, we get
\[
 \begin{aligned}
 \operatorname{Tr}_{\mathcal C}(T)
 &=\sum_{H_0g\in H_0\backslash\Gamma}
       \langle T\delta_g,\delta_g\rangle\\
 &=[H_D:H_0]\sum_{H_Dg\in H_D\backslash\Gamma}
       \langle P_0(g^{-1}D)\delta_1,\delta_1\rangle
 \le [H_D:H_0]\le 2 .
 \end{aligned}
\]
Here each summand in the first line is independent of the representative
and the inequality follows from the finite sums of translates above.

If $T\ne0$, some $f=1_{[\epsilon,1]}(T)$ with $\epsilon>0$ is
nonzero. It has finite trace because $f\le\epsilon^{-1}T$. Since
$R(Q)\subset\mathcal C$ commutes with $f$, the map
$q^{\mathrm{op}}\mapsto fR(q)f$ is a normal unital representation of
$Q^{\mathrm{op}}$ in $f\mathcal C f$. Its image $N$ has no nonzero
amenable direct summand. Indeed, its kernel is given by a central
projection, so $N$ is isomorphic to a nonzero central summand of
$Q^{\mathrm{op}}$. Likewise the image $B$ of $A$ is diffuse as a
nonzero normal quotient of $A$, and $B\subset Z(N)$.
If $H_0$ is amenable then $f\mathcal C f$ is amenable.
The trace-preserving expectation onto $N$ gives a contradiction.

\medskip\noindent{\textbf{Using solidity in a corner.}}
In the remaining cases $H_0$ is ICC. An element of $P_+$ with finite
conjugacy class commutes with a finite-index subgroup of the
translations, forcing its linear part to be the identity.
Commutation with nonzero powers of the upper and lower elementary
unipotents of $\mathrm{SL}_2(\mathbb Z)$ forces its translation part
to be zero. The assertion for $P_-$ follows by isomorphism.

Thus $\mathcal C$ is a semifinite factor. Because $B$ is diffuse
and $f$ has finite trace, choose a nonzero projection $p\in B$
with $\operatorname{Tr}_{\mathcal C}(p)\le1$.
Centrality in $N$ ensures that $pNp$ is nonamenable.
By comparison there is $v\in\mathcal C$ with
$v^*v=p$ and $vv^*\le1\otimes e_{11}$. In the resulting corner of
$L(H_0)^{\mathrm{op}}$, the algebra $v(pNp)v^*$ commutes with the
diffuse abelian algebra $v(pBp)v^*$. Solidity passes to the opposite
algebra by taking opposite relative commutants. It passes to corners
of this $\mathrm{II}_1$ factor by adjoining a diffuse abelian algebra
on the complementary projection when nonzero and then cutting back.
The relative commutant in the corner is therefore amenable, and it
admits a trace-preserving expectation onto $v(pNp)v^*$. This
contradiction proves $P_0(D)=0$.

Finally each $g\ne1$ is nonscalar in either representation, and its
fixed points in the projective plane form a finite union of
projectivized real eigenspaces, all proper. Their union over $g\ne1$
is an invariant $P_0$-null set by countability.
\end{proof}

\Needspace{7\baselineskip}
\proofmark{Lemma 3.2. The orbit count}{mark:lem:count-sections}
\begin{lemma}[Counting along a free endpoint orbit]\label{lem:count-sections}
Let $E\subset W$ be Borel. If, for each fixed $Y$, the points of $E$
have at most $k$ distinct $X$-values, then
\[
 2^n\alpha(E)
 \le \sum_{g\in\Gamma}\|P(E)U\delta_g\|^2
 \le k\alpha(W) \qquad(n\ge1).
 \tag{H}\label{eq:atom-count}
\]
Thus $\nu(E)=0$. For at most $k$ values of $Y$ at each fixed $X$,
the same assertion holds with $V$ replacing $U$.
\end{lemma}
\begin{proof}
All projections here act on the ambient $\mathcal D$. By
Lemma~\ref{lem:endpoint-subspaces} and the scalar law of $T_\circ$
at $\widehat1$, the points $gX(z)$ are all distinct for
$\alpha$-almost every $z\in W$. The action of $(g,1)$ keeps $Y(z)$
fixed, so at most $k$ of the points $(g,1)z$ belong to $E$, regardless
of the number of matrices with the same pair of endpoints.
Using $U\delta_g=D(g,1)\xi$, covariance, invariance of $W$ and
Tonelli's theorem, we have
\[
 \begin{aligned}
 \sum_{g\in\Gamma}\|P(E)U\delta_g\|^2
 &=\sum_{g\in\Gamma}\alpha((g,1)^{-1}E)\\
 &=\int_W\sum_{g\in\Gamma}1_E((g,1)z)\,d\alpha(z)
 \le k\alpha(W).
 \end{aligned}
\]
Thus $P(E)U$ is Hilbert--Schmidt. Testing on the orthonormal family
$\{\widehat w:w\in F_n\}$ in its domain and using \eqref{eq:walsh},
\[
 2^n\alpha(E)=\sum_{w\in F_n}\|P(E)U\widehat w\|^2
 \le\|P(E)U\|_{\rm HS}^2 .
\]
The index $n$ here selects a finite test family after the ultraproduct
has been taken. Letting $n\to\infty$ with $k$ fixed gives the claim.
In the reverse direction $V\delta_g=D(1,g^{-1})\xi$, so the integral
counts $(1,g^{-1})z$ with distinct $g^{-1}Y(z)$ at unchanged $X(z)$
by the scalar law of $S_\circ$. The lower bound follows from
\eqref{eq:walsh} for $V$. Neither count requires quasi-invariance
of $\alpha$ or preservation of the group cyclic subspace by $P(E)$.
\end{proof}

\Needspace{7\baselineskip}
\proofmark{Corollary 3.3. Conditional laws}{mark:lem:endpoint-conditionals}
\begin{corollary}[Conditional laws of the endpoints]\label{lem:endpoint-conditionals}
Under $\nu$ the conditional laws of $X$ given $Y$ and of $Y$ given $X$
are nonatomic almost everywhere. Both marginals vanish on all proper
projective subspaces.
\end{corollary}
\begin{proof}
The marginal assertion follows from Lemma~\ref{lem:endpoint-subspaces}
and the two scalar laws. Choose a Borel probability kernel
$y\mapsto\kappa_y$ for $X$ given $Y=y$ on these standard Borel spaces [\paperref{PW}, Theorem~2.11],
assigning a probability also on the exceptional Borel null set.
For a compatible metric $d$ on $\mathcal X$ we have
\[
 m(x,y)=\kappa_y(\{x\})=\lim_{j\to\infty}
        \int 1_{\{d(x,u)\le 1/j\}}\,d\kappa_y(u).
\]
This is jointly Borel by integration against a Borel kernel. For each
integer $k\ge1$, the Borel set
$E_k=\{z\in W:m(X(z),Y(z))\ge1/k\}$ has at most $k$ distinct
$X$-values for every fixed $Y$, since $\kappa_y$ is a probability.
By Lemma~\ref{lem:count-sections}, $\nu(E_k)=0$. Disintegration gives
\[
 0=\nu\Big(\bigcup_{k\ge1}E_k\Big)
   =\int \kappa_y\{x:m(x,y)>0\}\,d\nu_Y(y).
\]
The integrand is the total atomic mass, so it vanishes almost
everywhere. Interchanging the endpoints and using the $V$ bound
proves the reverse assertion.
\end{proof}

\Needspace{10\baselineskip}
\section{A criterion on rank-two matrices}\label{sec:flags}

\paragraph{The spectral space used below.}
Let $V_{\mathbb R}=\mathbb R^3$ and let $\mathcal R$ be the rank-two
stratum of $\mathbb P(\operatorname{End}V_{\mathbb R})$.
The first projection identifies $W$ equivariantly with a relatively
closed subset of $\mathcal R$. Indeed, on group points the second
coordinate is the projective adjugate of the first, and the adjugate
is continuous and nonzero at rank two. Thus the image of $W$ is precisely
the inverse image of $\mathcal Z$ under the continuous map
$[Z]\mapsto([Z],[\operatorname{adj}Z])$ on $\mathcal R$.
Write $P_W(F)=P(F\cap W)$ using this identification. Its total
projection on $\mathcal D$ is $e$, so restriction to $e\mathcal D$
gives a normalized projection-valued measure.

For the application take the following subspace
\[
 \mathcal H_W=\overline{\operatorname{span}}\{
     P(E)D(s)\zeta:s\in\Lambda,\ E\subset W\text{ Borel}\}
       \ \subset\ e\mathcal D.
\]
It reduces both $D$ and $P_W$. Indeed, on these generators, $P_W(F)$
intersects $E$ with $F$ and $D(t)$ replaces $(E,s)$ by $(tE,ts)$.
The same applies to the adjoints. For each fixed $s$, the assignment
$1_E\mapsto P(E)D(s)\zeta$ extends to a unitary from $L^2(W,s_*\nu)$
onto the corresponding spectral cyclic subspace. As $W$ is standard
Borel and $\Lambda$ is countable, $\mathcal H_W$ is separable even when
$\mathcal D$ is not.

Enumerate $\Lambda=\{s_j:j\ge1\}$ and put
\[
 \mu=\sum_{j\ge1}2^{-j}(s_j)_*\nu .
\]
All weights are positive. For every Borel $F\subset\mathcal R$,
\[
 \mu(F)=0\ \Longleftrightarrow\
 P_W(F)D(s_j)\zeta=0\ \text{for all }j\
 \Longleftrightarrow\ P_W(F)|_{\mathcal H_W}=0 .
 \tag{D}\label{eq:control}
\]
The last equivalence uses commutativity of the spectral projections.
Left translation permutes the family of measures, so $\mu$ is
quasi-invariant. The law of $\zeta$ alone need not detect all the
spectral projections of a space generated by translates.

\paragraph{Change of the endpoint law.}\label{par:transfer}
Let $\pi_4([Z])=(X,Y)=(\operatorname{im}Z,\ker Z)$.
The two coordinates of $s_j$ act separately by invertible maps.
Hence each $\beta_j=(\pi_4)_*((s_j)_*\nu)$ has the two nonatomic
conditional laws of Corollary~\ref{lem:endpoint-conditionals}.
Write $\beta=\sum_j2^{-j}\beta_j$. For kernels $\kappa_{j,y}$ of
$X$ given $Y=y$ under $\beta_j$, the corresponding kernel under
$\beta$ is
\[
 \kappa_y=\sum_j w_j(y)\kappa_{j,y},\qquad
 w_j=\frac{d(2^{-j}(\beta_j)_Y)}{d\beta_Y}.
\]
The weights sum to one almost everywhere and the formula follows by
integration on rectangles. On a $(\beta_j)_Y$-null exceptional set
the weight $w_j$ vanishes $\beta_Y$-almost everywhere. Countability
therefore gives nonatomicity. For a probability $\beta'=r\beta$,
the new kernel is
\[
 \kappa'_y(dx)
   =\frac{r(x,y)\,\kappa_y(dx)}{\int r(v,y)\,d\kappa_y(v)}
       \qquad(\beta'_Y\text{-almost every }y).
\]
The denominator is the density of $\beta'_Y$ relative to $\beta_Y$,
positive and finite at $\beta'_Y$-almost every point. All these
observations apply with $X,Y$ interchanged. A fixed restriction of
the matrix law to a set of positive probability, followed by
normalization, induces such an absolutely continuous change of its
endpoint law.

\Needspace{7\baselineskip}
\proofmark{Theorem 4.1. Geometric criterion}{mark:thm:geometry}
\begin{theorem}[Geometric criterion]\label{thm:geometry}
Let $U$ be a unitary representation of $\Lambda=\Gamma\times\Gamma$
on a separable Hilbert space $\mathcal H$, with a projection-valued
measure $P$ on $\mathcal R$ satisfying
\[
 P(\mathcal R)=I_{\mathcal H},\qquad U_sP(E)U_s^*=P(sE),
 \qquad s[Z]=[gZh^{-1}],\quad s=(g,h).
\]
Suppose that a probability $\mu$ on $\mathcal R$ satisfies
$\mu(E)=0$ if and only if $P(E)=0$. If the conditional laws of $X$
given $Y$ and of $Y$ given $X$ are both nonatomic almost everywhere,
then $U\prec\lambda_\Lambda$.
\end{theorem}

The notation $U,P,\mu$ in this criterion is local. In the application
they are $D|_{\mathcal H_W}$, $P_W|_{\mathcal H_W}$ and the mixture
in \eqref{eq:control}. The proof in Section~\ref{sec:end} uses no
projection property of the two positive operator-valued measures in
Section~\ref{sec:pvm}.

\Needspace{7\baselineskip}
\proofmark{Lemma 4.2. Flag probabilities}{mark:lem:noflag}
\begin{lemma}\label{lem:noflag}
In the setting of Theorem~\ref{thm:geometry}, let $E$ be an invariant
set of positive measure admitting a measurable equivariant field of
probabilities on lines in $X$. Then the representation on
$P(E)\mathcal H$ is weakly contained in $\lambda_\Lambda$. This
conclusion does not require the two nonatomicity assumptions.
\end{lemma}
\begin{proof}
For each line $L\subset X$ take the pair of complete flags
\[
 (L\subset X),\qquad (Y\subset Z^{-1}L).
\]
Here $Z^{-1}L$ is the inverse image of $L$, a plane containing $Y$.
The identity $(gZh^{-1})^{-1}(gL)=h(Z^{-1}L)$ proves equivariance.
Pushing the field forward gives a probability kernel to pairs of
flags. Apply \hyperref[par:flagabs]{flag absorption} from
Section~\ref{sec:pvm} to the restricted representation.
\end{proof}

\paragraph{Directions at the endpoints.}
Each $[Z]$ determines the projective class $p$ of an isomorphism
$V_{\mathbb R}/Y\to X$. This identifies $\mathcal R$ with a smooth
bundle of triples $(X,Y,p)$. In smooth local orthonormal frames
$U_X,W_Y$ of $X,Y^\perp$, identifying $V_{\mathbb R}/Y$ with
$Y^\perp$, the coordinate formulas are
\[
      p=[U_X^{\mathsf T}ZW_Y],\qquad
      [Z]=[U_X p W_Y^{\mathsf T}]
\]
with a representative of $p$ in the second formula. Image and
kernel depend smoothly on a matrix of constant rank. A nonzero
tangent at $X$ is a map $T:X\to V_{\mathbb R}/X$ and gives the line
$\ker T$. A nonzero tangent at $Y$ is a map
$T:Y\to V_{\mathbb R}/Y$ and gives the line $p(\operatorname{im}T)$
after lifting to a triple. Scaling $T$ has no effect. The derivative
on each Grassmannian is composition with the induced quotient map
on the left and the inverse restriction on the right. Hence both
assignments transform by $g$ on lines in $X$.

\Needspace{10\baselineskip}
\section{Local rescalings and tangent directions}\label{sec:scenery}

\proofmark{Lemma 5.1. Local rescalings}{mark:lem:scenery}
\begin{lemma}\label{lem:scenery}
Let $\mu(dz,dx)=\beta(dz)\mu_z(dx)$ be a probability on a measurable
family of smooth $d$-manifolds over a standard Borel base, given in
countably many measurable smooth charts. Suppose that $\mu_z$ is
nonatomic for $\beta$-almost every $z$. Consider countably many
partial Borel isomorphisms
\[
 \tau(z,x)=(Sz,F_z(x))
\]
preserving the measure class between their domains and ranges.
Here $S$ is a partial Borel isomorphism and the fiber maps are
restrictions of smooth local diffeomorphisms. After countable
splitting, require the extensions in coordinates to be defined on
fixed open neighborhoods and jointly measurable together with their
derivatives. Suppose either $d=2$, or $d=3$ and in a common system
of measurable tangent frames with model space $\mathfrak{sl}_2(\mathbb R)$
the fiber derivatives are nonzero scalars times $\operatorname{Ad}(g)$,
$g\in\mathrm{PGL}_2(\mathbb R)$. Assume that on no invariant set of
positive measure is there a measurable field of probabilities on
projective tangent spaces equivariant under the fiber derivatives.
Here invariance means $1_E(\tau p)=1_E(p)$ almost everywhere on
each domain, and equivariance means $\lambda_{\tau p}=[DF_z(x)]_*
\lambda_p$ there on $E$.

Then in every bounded chart, writing $\mu_z$ in the chart at
$p=(z,x)$ and $r=e^{-t}$, we have
\[
   \frac{\mu_z(x+r\,\cdot)}{\mu_z(\overline B(x,r))}
       \longrightarrow \frac{du}{\omega_d},\qquad
       \omega_d=\operatorname{vol}(B(0,1)),
   \tag{L}\label{eq:flat}
\]
locally weakly in probability for $d\mu(p)\,dt/T$ on $0<t<T$ as
$T\to\infty$. This conclusion persists under every fixed absolutely
continuous change of the probability, including restriction to a fixed
set of positive mass, with the fibers normalized anew. We make no
assertion of absolute continuity of the fiber laws.
\end{lemma}

\begin{proof}
We keep track of the direction of a displacement even if the rescaled
displacement tends to zero. This will exclude mass at the origin.
Gaussian smoothing and an entropy identity will then distinguish the
Lebesgue ray among the remaining possible limits.

\medskip
\noindent{\textbf{Coordinates and tightness.}}
Use the chart under consideration as the first piece of a countable
Borel partition into bounded coordinate pieces. Add the piece index
to $z$ and normalize the conditional laws on the pieces of positive
conditional mass. The remaining charts can be subdivided and translated
so that all laws are carried by a fixed box. Retain all restrictions
of each map between pairs of source and target pieces. Invariance and
equivariance for these restrictions are equivalent to the original
conditions, with tangent vectors expressed in the chosen coordinates.
We can split further into branches on which $F_z$ is uniformly
bi-Lipschitz. Indeed, on a rational ball require
\[
 \sup_u\|DF_z(u)-D_0\|\le \tfrac12\sigma_{\min}(D_0)
\]
for an invertible rational matrix $D_0$, where $\sigma_{\min}$ is its
smallest singular value. The same non-strict bound on a countable dense
set suffices by continuity. Integration along segments gives both
Lipschitz bounds. These measurable tests cover the domains by countably
many choices. All assertions below are modulo null sets, which can be
saturated by finite compositions of the countably many branches and
their inverses.

Write $B_R=\overline B(0,R)$ and
$m_{p,r}(E)=\mu_z(x+rE)/\mu_z(x+rB_1)$. For $R\ge1$,
\[
 \int m_{p,r}(B_R)\,d\mu_z(x)\le C_d(1+R)^d.
\]
Indeed, partition into half-open cubes of diameter $r$. For $x$ in a
cube of positive mass, that mass bounds the denominator from below.
After integration on the cube we only have to sum the masses of
neighboring cubes, each counted at most $C_d(1+R)^d$ times. With
$w(u)=(1+|u|)^{-d-3}$, summing over dyadic annuli gives, for $m=m_{p,r}$,
\[
 m(w)\ge 2^{-d-3},\qquad
 \mathbb E\,m(w1_{\{|u|>R\}})\le C_d R^{-3},\qquad
 \mathbb E\,m((1+|u|)w)\le C_d .
\]
These estimates hold on every fiber at every scale.

A ray $[m]$ is a nonzero positive measure up to multiplication by a
positive constant, with $m(w)<\infty$. Give it the weak probability
topology of $\rho=wm/m(w)$. This identifies the ray space with all
probabilities on $\mathbb R^d$, by taking $w^{-1}\rho$ as representative.
For $m_{p,r}$ lift $\rho$ by $u\mapsto(u,[u])$ to a probability
$\widehat\rho_{p,r}$ on the closed space
\[
 \mathcal C=\{(u,l)\in\mathbb R^d\times\mathbb P^{d-1}:u\in l\}.
\]
This is defined since the conditional laws are nonatomic. The
direction coordinate is compact and the expected first moment in $u$
is uniformly bounded. The laws of the lifted probabilities are
therefore tight, by compactness of the sets of probabilities with
bounded first moment and Markov's inequality.

Along any sequence $T\to\infty$, pass to a subsequence with joint
weak convergence of $p$ and $\widehat\rho_{p,r}$ for
$d\mu(p)\,dt/T$, $0<t<T$, in a Polish realization of the center space.
Write $\widehat\kappa_p$ for the limiting conditional law given $p$,
and $\kappa_p$ for its image on rays by forgetting the directions.
Because the center law is fixed, tests continuous and bounded in the
lifted probability may be multiplied by arbitrary $L^1(\mu)$ tests
in $p$, by approximation. We may also use bounded jointly measurable
tests continuous in the lifted probability for each $p$. Indeed,
on a common compact set of arbitrarily high probability, approximate
the resulting measurable family in the separable space of continuous
functions, in mean supremum norm.

\medskip
\noindent{\textbf{Fixed changes of density.}}
Let $\widetilde\mu=k\mu$ be a fixed probability. At its typical
center $0<k(p)<\infty$. For $m=m_{p,r}$ put
\[
 \Delta_R=\int_{B_R}|k(z,x+ru)-k(p)|\,dm(u),\qquad
 d_r=\int_{B_1} k(z,x+ru)\,dm(u).
\]
The first quantity is $m(B_R)$ times the mean absolute error of $k$
in the ball of radius $Rr$. The latter tends to zero by differentiation
of Radon measures by balls [\paperref{Ry}, Theorem~6.23], applied on each fiber
to $|k-q|$ for rational $q$ tending to $k(p)$. The first factor is
tight by the cube estimate. Both assertions persist for the new law of centers by truncating
$k$ and then bounding the discarded probability. Thus $\Delta_R\to0$
and $d_r\to k(p)$ in averaged probability. The normalization of the
conditional law cancels in the ratio defining $\widetilde m$, and
\[
 \|\widetilde m-m\|_{\mathrm{TV},B_R}
 \le \frac{\Delta_R+m(B_R)\Delta_1}{d_r}
 \ \longrightarrow\ 0
\]
in that probability. The same bound holds after attaching directions.
For the tails use the preceding weighted estimate for $\widetilde m$
under $\widetilde\mu$ and for $m$ under $\mu$, truncating $k$ for
the latter. Since both weighted masses are bounded away from zero,
the lifted probabilities for the two laws approach one another in
total variation in averaged probability under $\widetilde\mu$.
Thus the new joint limit on the \emph{same subsequence} has center
law $\widetilde\mu$ and the same kernels $\widehat\kappa_p,\kappa_p$.

\medskip
\Needspace{5\baselineskip}
\proofmark{Transport across a branch}{sec5-transport}
\noindent{\textbf{Transport across a branch.}}
For a branch $\tau:E\to E'$ of positive mass let
\[
 a_z=\mu_z(E_z),\qquad q=\frac{d\tau_*(\mu|_E)}{d\mu},\qquad
 b_w=\int q(w,y)\,d\mu_w(y).
\]
Then $S_*(a\beta)=b\beta$. Since $S$ is one-to-one, uniqueness
of disintegration gives for $a\beta$-almost every $z$
\[
 (F_z)_*(\mu_z|_{E_z})=k_z\mu_{Sz},\qquad
 k_z(y)=\frac{a_z q(Sz,y)}{b_{Sz}}.
\]
In particular $0<k_z(F_z(x))<\infty$ almost everywhere on $E$.
Use the source law $\sigma=\mu|_E/\mu(E)$ and its exact image
$\tau_*\sigma$. Both have fixed densities relative to $\mu$.
Their conditional laws $\lambda_z=\mu_z|_{E_z}/a_z$ and
$\lambda'_{Sz}=(F_z)_*\lambda_z$ therefore give the same limiting
kernels as before at the corresponding centers. More explicitly,
in a joint limit sampled from $\sigma$ with both lifts recorded,
the two conditional marginals given $p$ are $\widehat\kappa_p$ and
$\widehat\kappa_{\tau p}$. For the target marginal transport a test of
$p$ by $\tau^{-1}$ and multiply by $d\tau_*\sigma/d\mu$.

Put $D=DF_z(x)$, $y=F_z(x)$, and
$H_r(u)=(F_z(x+ru)-y)/r$ on the rescaled branch. If $L\ge1$ bounds
both Lipschitz constants, the ratio
$c_r=\lambda'_{Sz}(y+rB_1)/\lambda_z(x+rB_1)$ satisfies
\[
 c_r\le \frac{\lambda_z(x+rB_L)}{\lambda_z(x+rB_1)},\qquad
 c_r^{-1}\le \frac{\lambda'_{Sz}(y+rB_L)}{\lambda'_{Sz}(y+rB_1)} .
\]
Thus both ratios are tight. In the lifted probabilities this factor
cancels exactly. Reweight the source lift by $w(H_r(u))/w(u)$,
normalize and push forward by $(u,[u])\mapsto(H_r(u),[H_r(u)])$.
The result is the target lift. The weight and its reciprocal are
uniformly bounded. On each fixed ball, differentiability gives
\[
 \sup_{0<|u|\le R}\frac{|H_r(u)-Du|}{|u|}\longrightarrow 0
\]
on the domain, so the directions converge uniformly there as well.
Using tightness for the remaining tail, the target lift differs by
a quantity tending to zero in weak distance in averaged probability
from the result of the same operation with $D$ in place of $H_r$.

For any invertible $D$ denote this last operation by $\widehat D$.
It uses the weight $w(Du)/w(u)$ and the map
$(u,l)\mapsto(Du,[D]l)$, also defined over zero.
It is jointly continuous in $D$ and the lifted probability, since
the weights and their inverses are locally uniformly bounded and
the maps converge uniformly on compact sets. The preceding
identification of the two marginals can thus be tested against
$h(p)\Phi(\widehat D\zeta)$, where $h$ is bounded measurable and
$\Phi$ belongs to a countable determining family of bounded continuous
functions of the lift $\zeta$. This gives
$\widehat\kappa_{\tau p}=(\widehat D)_*\widehat\kappa_p$ and hence
\begin{equation}\label{eq:scenery-equivariance}
 \kappa_{\tau p}=([m]\mapsto[D_*m])_*\kappa_p.
\end{equation}
The same transport holds for a smooth change of fiber coordinates
and the corresponding image law. Translating $t$ by a fixed $s$
changes the average of a bounded test only by $O(|s|/T)$ and induces
the dilation $e^s I$. Using a countable dense set of $s$ and
continuity, we obtain invariance of $\kappa_p$ under all positive
dilations for almost every $p$.

\medskip
\noindent{\textbf{Mass at the origin.}}
Only now consider $O=\{0\}\times\mathbb P^{d-1}$. For a lifted
probability $\zeta$ giving $O$ positive mass, let $P_0(\zeta)$ be the
direction marginal of $\zeta|_O/\zeta(O)$. The weight defining
$\widehat D$ is one on $O$, so positivity of this mass is preserved
and $P_0(\widehat D\zeta)=[D]_*P_0(\zeta)$. Consequently
\[
 \int_{\{\zeta(O)>0\}} P_0(\zeta)\,d\widehat\kappa_p(\zeta)
\]
is a measurable equivariant finite measure on projective tangent
directions. Where its mass is positive we can normalize it, giving
a forbidden field on an invariant set. Thus for almost every $p$,
$\kappa_p$-almost every ray gives zero mass to the origin.

\medskip
\noindent{\textbf{The function obtained by Gaussian smoothing.}}
For the centered Gaussian density $\gamma_B$ of positive definite
covariance $B$ put
\[
 H_B(m)=-\int\gamma_B(u)\log((\gamma_B*m)(u))\,du,\qquad
 J_p(B)=\int (H_B-H_I)(m)\,d\kappa_p([m]).
\]
The difference is independent of the representative of the ray.
Uniformly for $B$ in a compact set of positive definite matrices
and $m=m_{p,r}$,
\[
 c\exp(-C(1+|u|^2))\le (\gamma_B*m)(u)
                \le C\,m(w)(1+|u|)^{d+3}.
\]
The lower bound uses $m(B_1)=1$ and the upper bound uses
$1+|v|\le(1+|u|)(1+|v-u|)$ and Gaussian decay. In particular
$\sup_B |H_B-H_I|\le C(1+\log^+m(w))$ on that compact set.
The bound on $\mathbb E\,m(w)$ gives
$\Pr(\log^+m(w)>s)\le C e^{-s}$ for $s>0$, hence uniform
integrability of this supremum.

For the representative $\bar m=m/m(w)$, Gaussian convolution and
its first two derivatives are continuous in $[m],B,u$. Indeed the
kernels divided by $w$ vanish at infinity uniformly on compact
parameter sets. Locally around any ray we have a positive lower
bound for $\bar m$ on some ball, giving the same type of Gaussian
lower bound with local constants. Dominated convergence now gives
joint continuity of the differences. By compact exhaustion and
uniform integrability the function $J_p$ is finite and continuous
for almost every $p$, and its integrals against bounded center tests
are the corresponding limits. The change of variables formula
\[
 H_B(D_*m)=\log|\det D|+H_{D^{-1}BD^{-\mathsf T}}(m)
\]
together with \eqref{eq:scenery-equivariance} and dilation invariance
gives, for $C_D=|\det D|^{-1/d}D$,
\[
 J_{\tau p}(C_D B C_D^{\mathsf T})
     =J_p(B)-J_p(C_D^{-1}C_D^{-\mathsf T}).
\]

\medskip
\Needspace{5\baselineskip}
\proofmark{Entropy after averaging the scale}{sec5-info}
\noindent{\textbf{Entropy after averaging the scale.}}
Fix $G\in\mathrm{GL}_d(\mathbb R)$, $A=A^{\mathsf T}$, $a>0$. Set
$B_s=e^{2sA}$ and $j_p(s)=J_p(GB_sG^{\mathsf T})$.
For a ray representative $m$ put $m'=(G^{-1})_*m$ and define
\[
 K_{s,m}(u)=e^{sA}\big(\nabla^2\log(\gamma_{B_s}*m')\big)(u)e^{sA}.
\]
We will prove that almost surely
\begin{align}
 &j_p(a)+j_p(-a)-2j_p(0) \notag\\
 &\quad\ge
 \int_{-a}^{a}(a-|s|)\int\!\!\int
 \|[A,K_{s,m}(u)]\|_{\rm HS}^2\,\gamma_{B_s}(u)\,du\,d\kappa_p([m])\,ds.
 \tag{2}\label{eq:info}
\end{align}
Here $[A,K]=AK-KA$. Once the common conull set for all parameters is obtained below,
replacing $G$ by $Ge^{s_0A}$ gives midpoint convexity at every $s_0$.
Continuity then gives convexity of $j_p$.
When the left side vanishes, nonnegativity and continuity in $s,u$ imply
\[
 [A,\nabla^2\log(\gamma_I*m')(u)]=0
       \quad\text{for all }u,\quad\text{for }\kappa_p\text{-almost every }m.
\]

Here are the finite-scale calculations. On one fiber take a random
vector $X$ of law $(G^{-1})_*\mu_z$ and let $f$ be its density after
adding independent Gaussian noise of covariance $V=e^{-2t}B_s$. Write
\[
 h=-\int f\log f,\quad H=\nabla^2\log f,\quad
 \mathcal I=\int f(\nabla\log f)(\nabla\log f)^{\mathsf T},\quad
 K=V^{1/2}HV^{1/2}.
\]
For symmetric $W$ let $D_W$ differentiate with respect to the covariance
and $\mathcal L_W=\sum W_{ij}\partial_{ij}$. Then
\[
 D_Wf=\tfrac12\mathcal L_W f,\qquad
 D_Wh=\tfrac12\operatorname{tr}(W\mathcal I),\qquad
 D_W\mathcal I=-\int f HWH.
\]
The first formula follows by differentiating the Gaussian, and the second
by integration by parts. For the third let $q=b^{\mathsf T}\nabla\log f$.
Since $fq=b^{\mathsf T}\nabla f$, the product rule gives
\[
 D_W(fq^2)=q\mathcal L_W(fq)-\tfrac12q^2\mathcal L_W f
 =\tfrac12\mathcal L_W(fq^2)-f(\nabla q)^{\mathsf T}W\nabla q.
\]
Integrate and polarize. Locally in positive definite $V$, $f$ and its
derivatives have Gaussian tail bounds, and the ratios of derivatives
to $f$ have polynomial growth by boundedness of $X$. These facts justify
the differentiations and integrations.

Put $b(s,t)=\operatorname{tr}(A^2V\mathcal I)$. Since $A$ commutes with $V$,
the preceding identities give
\begin{align*}
 \partial_s^2 h&=2b(s,t)-2\int f\operatorname{tr}(AKAK),\\
 \partial_t b&=-2b(s,t)+2\int f\operatorname{tr}(A^2K^2),\\
 \partial_s^2 h&=-\partial_t b+\int f\|[A,K]\|_{\rm HS}^2 .
\end{align*}
The last line uses
$\|[A,K]\|_{\mathrm{HS}}^2=2\operatorname{tr}(A^2K^2-AKAK)$
for symmetric $A,K$. Differentiating the
mixture density for $Y=X+V^{1/2}N$, with $N$ standard Gaussian,
also gives
\[
 V^{1/2}\nabla\log f(Y)=-\mathbb E[N\mid Y],\qquad
 K(Y)=\operatorname{Cov}(N\mid Y)-I.
\]
Indeed, dividing the scaled Hessian of $f$ by $f$ gives the
conditional second moment of $N$ minus $I$, and taking the Hessian
of the logarithm subtracts the outer product of the conditional mean.
By conditional Jensen, $0\le b\le\operatorname{tr}(A^2)$ and
$\mathbb E\|K(Y)\|_{\mathrm{HS}}^4\le8(\mathbb E|N|^8+d^2)$.
The sign of $\partial_s^2 h$ at fixed scale is not needed.

Integrate the formula for $\partial_s^2h$ against $(a-|s|)_+\,ds$
and average over $0<t<T$. The left side becomes the average of
$h(a,t)+h(-a,t)-2h(0,t)$. The term involving $\partial_t b$ contributes
\[
 \frac1T\int_{-a}^a (a-|s|)(b(s,0)-b(s,T))\,ds,
\]
of absolute value at most $a^2\operatorname{tr}(A^2)/T$. For
$x,u$ independent of laws $\mu_z,\gamma_{B_s}(u)\,du$ the point
$G^{-1}x+ru$ has density $f$. With $M=\mu_z(x+rB_1)$ we have
\begin{align*}
 f(G^{-1}x+ru)
  &=r^{-d}M\big(\gamma_{B_s}*((G^{-1})_*m_{p,r})\big)(u),\\
 h(s,t)&=d\log r-\int\log M\,d\mu_z(x)-\log|\det G|\\
 &\hspace{17mm}+\int H_{GB_sG^{\mathsf T}}(m_{p,r})\,d\mu_z(x).
\end{align*}
The integral of $-\log M$ is bounded by the entropy of the finite
partition into cubes of diameter $r$ meeting the box. The first
three terms cancel in the second difference. Moreover,
$K(G^{-1}x+ru)=K_{s,m_{p,r}}(u)$, since $M$ stays fixed under
differentiation in $u$ and the two factors $r$ from $V^{1/2}$
cancel the two spatial derivatives at scale $r$.

\medskip
\Needspace{5\baselineskip}
\proofmark{Localization before choosing the frame}{sec5-local}
\noindent{\textbf{Localization before choosing the frame.}}
Write $L_p,R_p$ for the two sides of \eqref{eq:info}. Average the
preceding calculation over $z$ and pass to the chosen subsequence.
Uniform integrability gives convergence of the entropy differences.
Continuity of the Gaussian derivatives and Fatou's lemma give lower
semicontinuity of the nonnegative integrated commutator term as a
function of the ray. Thus $\int L_p\,d\mu\ge\int R_p\,d\mu$.

For a fixed triple $(G,A,a)$ suppose $E=\{p:L_p<R_p\}$ has positive
mass. Repeat the finite-scale calculation with $\mu|_E/\mu(E)$.
Now the base law is $\mu_z(E_z)\,d\beta(z)/\mu(E)$ and the conditional
law is $\mu_z|_{E_z}/\mu_z(E_z)$ on the active fibers. The estimates
above apply to these probabilities. By the fixed change of density
argument, the limiting ray kernel is still $\kappa_p$ on $E$ along
the original subsequence. Hence $\int_E L_p\,d\mu\ge\int_E R_p\,d\mu$,
a contradiction. This uses neither invariance of $E$ nor the conclusion
of the lemma on the restricted set.

First obtain \eqref{eq:info} on a common conull set for a countable
dense family of parameters. The left side is continuous in $(G,A,a)$.
The right side is lower semicontinuous by Fatou's lemma, using
$(a-|s|)_+$ on the full real line. The inequality therefore holds
on this same set for every triple. In particular $G$ may now depend
on the center.

\medskip
\noindent{\textbf{The minimum set in a hyperbolic plane.}}
Use frames $C_p$ from the model tangent space to the chart coordinates,
rescaled to absolute determinant one. In dimension two take the
coordinate frame. In the rest of this proof let $\rho$ denote the
standard representation of
$\mathrm{SL}_2(\mathbb R)$ in dimension two and the adjoint representation
in dimension three, with the Frobenius inner product on
$\mathfrak{sl}_2(\mathbb R)$. Consider
\[
 \mathcal O_p=
 \{C_p\rho(g)\rho(g)^{\mathsf T}C_p^{\mathsf T}:
                 g\in\mathrm{SL}_2(\mathbb R)\}.
\]
This is a copy of the hyperbolic plane
$\mathrm{SL}_2(\mathbb R)/\mathrm{SO}_2$. Indeed
$\operatorname{Ad}(g)^{\mathsf T}=\operatorname{Ad}(g^{\mathsf T})$,
and the image of $gg^{\mathsf T}$ under the adjoint representation
determines this positive matrix of determinant one, since two
matrices giving the same conjugation differ by a scalar. To see
the geometry directly, write
\[
 gg^{\mathsf T}=\begin{pmatrix}u+v&w\\w&u-v\end{pmatrix},
 \qquad u^2-v^2-w^2=1,\quad u>0.
\]
This is the hyperboloid model with Klein coordinates $(v/u,w/u)$.
Congruence by matrices of absolute determinant one preserves this
sheet and its Lorentz form. The geodesic from the identity with
diagonal direction is represented by
$\operatorname{diag}(e^{2s},e^{-2s})$, a plane section through the
origin. Rotations, changes of speed and congruence therefore give
all geodesics in $\mathcal O_p$ as $Ge^{2sA}G^{\mathsf T}$ with
$G=C_p\rho(g)$ and $A=d\rho(H)$ for a symmetric traceless
$2$-by-$2$ matrix $H$.

Congruence by $C_D$ carries these planes isometrically to one
another. In model coordinates the map is induced by a projective
$2$-by-$2$ matrix, including the determinant-negative component
acting by a reflection composed with an orientation-preserving
isometry. In the adjoint case a residual scalar sign cancels in
congruence. The boundary consists of rays of rank-one positive
matrices and hence identifies with $\mathbb P^1$ via their images.
It maps equivariantly
to the projective tangent space via $C_p$, in the adjoint case
by first sending a line to the unique projective class of nonzero
nilpotent matrices having that line as both image and kernel.

The restriction of $J_p$ is geodesically convex by \eqref{eq:info}
and changes by an additive constant under transport. If the infimum
is unattained, every minimizing sequence tends to the same ideal
point. Indeed it escapes compact sets. If two ideal limits differed,
the open chord between them in the Klein disk would lie in every
closed sublevel strictly above the infimum, by convexity and passage
to limits of segments. This is impossible even if the infimum is
$-\infty$. Use the point mass at the unique end in this case.

If the nonempty minimum set has empty interior relative to the plane,
it is a point, a segment, a ray or a complete geodesic, since three
noncollinear points would give a triangle. For bounded sets use the
visual probability at the midpoint, obtained by sending uniform
directions there to their ideal ends. For unbounded sets use equal
weights on the one or two ideal ends. All choices are equivariant.
For measurability, compute the infimum and a minimizing sequence
using a countable dense set, using levels $-n$ if necessary.
Intersection of the minimum set with a compact ball is detected by
compact minimization, and nonempty interior by containment of a
closed ball from a countable basis. This also determines the closure
of the minimum set in the closed disk by countable tests on open
sets, and hence its ideal ends. For a bounded segment its midpoint
is the unique center of the smallest containing ball, obtained by
approximating the minimum of the maximal distance on a countable
dense set. Thus the cases considered give measurable fields on
invariant sets, which must all be null.

\medskip
\Needspace{5\baselineskip}
\proofmark{Rigidity in the equality case}{sec5-rigid}
\noindent{\textbf{Rigidity in the equality case.}}
For a remaining center choose $G=C_p\rho(g)$ with $g\in\mathrm{SL}_2(\mathbb R)$
such that $GG^{\mathsf T}$ lies in the interior of the minimum set
in $\mathcal O_p$. No equivariant choice is
needed here. Each generator $A=d\rho(H)$ gives a short segment of
minima through this point. The equality case of \eqref{eq:info}
makes the Hessian of $P(u)=\log(\gamma_I*((G^{-1})_*m))(u)$ commute
everywhere with $A$ for $\kappa_p$-almost every ray. Use the two
generators from $\operatorname{diag}(1,-1)$ and $E_{12}+E_{21}$
simultaneously. Their common commutant consists of scalars.
In dimension two this is immediate. In the ordered orthonormal
basis $E_{12},(E_{11}-E_{22})/\sqrt2,E_{21}$ the adjoint generators are
\[
 \operatorname{diag}(2,0,-2),\qquad
 \begin{pmatrix}
 0&-\sqrt2&0\\ -\sqrt2&0&\sqrt2\\0&\sqrt2&0
 \end{pmatrix}.
\]
The first forces a commuting matrix to be diagonal and the second
equates all diagonal entries.

If $\nabla^2P=c(u)I$, then for $i\ne j$,
$\partial_j c=\partial_i^2\partial_jP=0$. Thus
$P=c|u|^2/2+b\cdot u+a_0$ with constant coefficients. Polynomial
growth of the convolution leaves only the constant case and $c<0$.
In the constant case, weight $(G^{-1})_*m$ by $e^{-|v|^2/2}$ and
normalize. Completing the square gives moment generating function
$e^{|u|^2/2}$, so the weighted probability is standard Gaussian.
Removing the weight shows that $m$ is proportional to Lebesgue
measure. For $c<0$ the convolution is integrable, so $m$ is finite
by Tonelli's theorem. The finite rays form a dilation-invariant
event. If it has positive probability, condition on it and normalize
each finite measure to total mass one. By dilation invariance the
expected masses on the annuli $2^k\le|u|<2^{k+1}$ are equal for
all $k\in\mathbb Z$. They sum to at most one and hence all vanish.
This would give mass one to the origin, already excluded.

Every subsequential limit therefore has only the Lebesgue ray.
This proves convergence in averaged probability to that constant
in the weighted ray topology. Since the unit sphere is Lebesgue-null
and the unit ball has positive volume, returning to unit-ball
normalization gives \eqref{eq:flat}. The first chart in the initial
partition was arbitrary, and its conditional normalization cancels
in the ball ratio. The fixed change of density argument proves the
last assertion.

We record that \eqref{eq:flat} alone also survives smooth changes
of fiber coordinates. Indeed its local convergence, with the uniform
weighted tail estimate from the cube argument, implies convergence
of the rays in the weighted topology. On each bi-Lipschitz branch
the transport computation, after forgetting directions, sends the
limit to the Lebesgue ray because the derivative is invertible.
Equivalently, the same calculation compares arbitrary chart laws
with their normalized restrictions to the branches by the fixed
change of density argument. Countably many branches suffice, since
one can discard a tail of arbitrarily small total mass.
\end{proof}

\Needspace{7\baselineskip}
\proofmark{Lemma 5.2. The terminal radius}{mark:lem:mass}
\begin{lemma}[Mass at the terminal radius]\label{lem:mass}
Suppose \eqref{eq:flat} holds. Then for every $\epsilon>0$,
\[
  \mu\{(z,x):\mu_z(\overline B(x,e^{-T}))>
                         e^{-(d-\epsilon)T}\}\longrightarrow0 .
\]
There are measurable sets $F_T$ of mass tending to one such that,
for almost every parameter, the restriction of its conditional
probability to $(F_T)_z$ assigns mass at most $e^{-dT+o(T)}$ to
\emph{every} ball of radius $e^{-T}$, with a uniform error.
\end{lemma}
\begin{proof}
Let $a_p(t)=-\log\mu_z(\overline B(x,e^{-t}))$. It is nonnegative,
finite at almost every center and nondecreasing. Comparing the
radii $1$ and $e^{-1}$ in \eqref{eq:flat} gives
$a_p(t+1)-a_p(t)\to d$ in averaged probability. The positive
deficit is at most $d$, so
\[
 D_T(p)=\frac1T\int_0^{T-1}(d-a_p(t+1)+a_p(t))_+\,dt
 \quad\text{satisfies}\quad\mathbb E_\mu D_T\longrightarrow0.
\]
For $T\ge2$ we have
\begin{align*}
 a_p(T)&\ge\int_{T-1}^T a_p(t)\,dt-\int_0^1 a_p(t)\,dt\\
       &=\int_0^{T-1}(a_p(t+1)-a_p(t))\,dt
       \ge d(T-1)-TD_T(p).
\end{align*}
Markov's inequality proves the first assertion without requiring
convergence of individual increments at $t=T$. Take increasing
$T_j\to\infty$ so the exceptional mass for $\epsilon=1/j$ is at
most $1/j$ for all $T\ge T_j$. On $[T_j,T_{j+1})$ let $F_T$ consist
of the good centers for this threshold. Cover each radius $e^{-T}$
ball by a bounded number of half-radius balls. For those meeting
$(F_T)_z$, recenter at a retained point and double the radius.
This gives the claimed uniform estimate for the unnormalized
restriction.
\end{proof}

\Needspace{7\baselineskip}
\proofmark{Corollary 5.3. Combining the bounds}{mark:cor:product}
\begin{corollary}\label{cor:product}
In a bounded product chart, let a probability be disintegrated in
a finite sequence of coordinates of dimensions $d_i$, each conditional
law given the preceding coordinates satisfying \eqref{eq:flat}.
There are restrictions of mass tending to one with a uniform ball bound
$e^{-(\sum_i d_i)T+o(T)}$ at radius $e^{-T}$.
\end{corollary}
\begin{proof}
Let $G_{i,T}$ be the set of good centers for stage $i$ given by
Lemma~\ref{lem:mass}, in the space of the first $i$ coordinates.
Intersect their inverse images in the full space to get $F_T$.
The lost mass is at most the sum of the exceptional probabilities.
For a product of balls $B_i$ of radius $e^{-T}$ integrate
$\prod_i 1_{G_{i,T}}1_{B_i}$ from the last coordinate to the first.
Each step costs at most $e^{-d_iT+o(T)}$, uniformly in the previous
coordinates off a null set. Thus the product has the desired bound.
A ball in a compact subchart lies in a product of balls of comparable
radii, and a fixed change in radius costs a bounded covering number.
No product law is assumed. The fixed reweightings of
Lemma~\ref{lem:scenery} precede this construction. No conditional
probability is renormalized on the moving sets $G_{i,T}$.
\end{proof}

\Needspace{10\baselineskip}
\section{Equivariant complements from first differences}\label{sec:jets}

Let \(V=\mathbb R^3\). Write \(z=(x,y,p)\) for a projective rank-two map \(Z:V\to V\), with \(x=\operatorname{im}Z\), \(y=\ker Z\). We view \(p\) as a projective linear isomorphism from \(T_y\mathbb P(V)\) to \(x\), using \(T_y\mathbb P(V)=\operatorname{Hom}(y,V/y)\). The choice of a generator of \(y\) disappears upon projectivization. Write \(k=(g,h)\) for elements of a countable group of pairs of invertible linear maps, with action \(k[Z]=[gZh^{-1}]\). In particular
\[
 p(kz)=[g|_x]\,p(z)\,[D_yh]^{-1}.
\]

\proofmark{Proposition 6.1. Equivariant complements}{mark:prop:jet-complements}
\begin{proposition}\label{prop:jet-complements}
Let $\mu$ be a probability on these triples whose measure class is quasi-invariant. Suppose both conditional endpoint laws ($y$ given $x$ and $x$ given $y$) satisfy the conclusion \eqref{eq:flat} of Lemma~\ref{lem:scenery}, also after restriction and reweighting. Suppose the conditional measures of \(p\) given \((x,y)\) are purely atomic. Assume that on no invariant set of positive measure is there an equivariant measurable field of probability measures on the lines in \(x\). Then there exist measurable equivariant assignments of a plane complementary to \(y\) and a line complementary to \(x\).
\end{proposition}

\begin{proof}
We first construct a plane complementary to $y$, using only the
conditional law of $y$ given $x$. We then apply this construction to
the transpose. The map $p$ identifies the two projective lines of
$x$ and $T_y\mathbb P(V)$ equivariantly. Thus no positive invariant
part admits a probability field on the latter. All fields are
understood modulo null sets.

\paragraph{Graphs and coordinate changes.}
Disintegrate $\mu(dx,dy,dp)=\beta(dx,dy)\lambda_{x,y}(dp)$. The set where
$\lambda_{x,y}(\{p\})>0$ is Borel by shrinking balls and has full
measure. Its sections over the endpoints are countable. By
Lusin--Novikov [\paperref{K}, Theorem~18.10] it splits into countably many
disjoint measurable graphs, which we refine into bounded chart pieces.
On each positive piece with domain $E$ and selected atom $p_j(x,y)$,
write $z=(x,y)$ with the graph index implicit. Its normalized law is
\[
 \sigma(dz)=c_j\,1_E(x,y)\lambda_{x,y}(\{p_j(x,y)\})\,\beta(dx,dy)
            =\alpha(dx)\rho_x(dy).
\]
Here $c_j$ normalizes the mass. Thus $\rho_x$ satisfies \eqref{eq:flat}.
The graph need not be invariant. Choose smooth frames of $x$
depending only on $x$, and use affine charts of $\mathbb P(V)$ for $y$.
Let $F(x,y)\in\mathrm{PGL}_2(\mathbb R)$ represent $p_j$ in these
frames and the coordinate tangent frame, with any Borel extension
outside the domain. We use no regularity of $F$.
Removing the saturation of the omitted null set ensures that all
arrows are described in the chosen charts.

Split each group element into the countably many arrows between
these pieces, retaining all source and target pairs. For a target
function $F'$ we have
\[
 F'(gx,hy)=[A(x)] F(x,y)[B]^{-1},\qquad B=D_yh.
\]
The restriction $A(x)$ of $g$ in the two frames is independent of $y$.
Write $h(y)=(Hy+c)/(by+d)$, with $b$ a row, and put
$\ell=b/(by+d)$, $[D]_0=D-\tfrac12\operatorname{tr}(D)I$.

\paragraph{Returns to a fixed set.}
Fix any measurable set $E_0$ of positive measure.
For almost every $z\in E_0$, the arrows from $z$ to $E_0$ have
sequences of derivatives $B$ with condition number tending to infinity
and infinitely many possible limits for the least expanded input line.
We prove this for each fixed $E_0$. A common exceptional set for
uncountably many such sets will not be needed.

Indeed, use \emph{all} incoming arrows from $E_0$ to $z$ to form
\[
 \mathcal O_z=\big\{BB^{\mathsf T}/|\det B|: B\text{ is the derivative of an arrow from }E_0\text{ to }z\big\}.
\]
This countable set of positive definite matrices of determinant one
is carried onto $\mathcal O_{z'}$ by $P\mapsto LPL^{\mathsf T}/|\det L|$
for each arrow $z\to z'$ in $E_0$ with derivative $L$. This follows
from composition and inversion.

If $\mathcal O_z$ is bounded, minimize
$\sup_{P\in\mathcal O_z}\operatorname{tr}(P^{-1}S)$ over positive
definite $S$ of determinant one. Boundedness of $\mathcal O_z$ bounds $P^{-1}$ as well, so the objective is continuous. It has compact
sublevels by the identity arrow. The minimizer is unique. For two
distinct minimizers their midpoint has determinant greater than one
by strict concavity of $\log\det$, and rescaling it to determinant one
would lower the objective. Approximate minimization on a countable
dense set proves measurability. The minimizer transforms by the same
rule as $P$ by invariance of $\operatorname{tr}(P^{-1}S)$, so projecting the centered Gaussian with covariance $S$
to lines gives an equivariant probability.

If unbounded, take the boundary accumulation set of $P/\operatorname{tr}P$
in the compact set of positive semidefinite trace-one matrices. It
consists of rank-one forms identified with their image lines and
is precisely the set of limits of the most expanded output line
along sequences of incoming arrows with condition number tending to
infinity. This follows by singular value decomposition. The set is
equivariant and measurable, being the decreasing intersection of the
closures of the normalized points with $\operatorname{tr}P\ge n$.
For instance, hitting a compact set is tested by vanishing distance
at every stage. If finite, take the uniform probability. Cardinalities
of compact sets of lines are detectable by intersections with disjoint
arcs from a countable base, and finite sets can be enumerated measurably.

Each exceptional case is invariant under returns in $E_0$.
A field on such a positive part extends to its saturation by using the
first available arrow in a fixed enumeration. Two choices differ by
a return, so the values agree. This contradicts the hypothesis.
Thus there are infinitely many limiting output lines almost everywhere.
Inverting the arrows proves the assertion on input lines.

\paragraph{Sampling first differences.}
For \(r=e^{-t}\), \(t>0\), define
\[
 D_{z,r}(v)=r^{-1}\log\big(F(x,y)^{-1}F(x,y+rv)\big)
       \in\mathfrak{sl}_2(\mathbb R),\qquad v\in\mathbb R^2.
\]
Use an inversion-symmetric logarithm chart at the identity and set the expression to zero where
it is undefined. We must sample $y+rv$ from the actual conditional law.
Ordinary translation of a singular measure need not preserve its class.

For positive rational $R$ and $z=(x,y)$ write
\[
 M_R(z,r)=\rho_x(\overline B(y,Rr)),\qquad
 P_R(z,r;dv)=\frac{1_{|v|\le R}\,\rho_x(y+r\,dv)}{M_R(z,r)} .
\]
The numerator uses the rescaled measure. At almost every center
$M_R>0$ for all $r>0$, and $P_R$ is a probability kernel. In probability for $d\bar\sigma_T=d\sigma(z)\,dt/T$
on $0<t<T$, \eqref{eq:flat} gives
\[
 P_R\ \longrightarrow\ U_R:=\frac{1_{|v|\le R}\,dv}{\pi R^2}
 \quad\text{weakly},\qquad
 \frac{M_R}{M_S}\longrightarrow\frac{R^2}{S^2}.
\]
In addition, for any fixed $L$,
\[
 \sup_{|u|\le L}
 \left|\frac{\rho_x(\overline B(y+ru,Rr))}{M_R(z,r)}-1\right|
        \longrightarrow0
 \tag{C}\label{eq:center}
\]
in the same probability. Sandwich the moving balls by balls with radii
$R\pm\epsilon$ at a finite $\epsilon$-net of centers in the rescaled
coordinates. All these boundaries have zero Lebesgue mass. Then let
$\epsilon$ decrease to zero.

Under $d\bar\sigma_T P_R$ the pair $y_0=y,\ y_1=y+rv$ has density
$1_{|y_1-y_0|\le Rr}/M_R((x,y_0),r)$ relative to the conditional product
$d\alpha(x)d\rho_x(y_0)d\rho_x(y_1)\,dt/T$. Its reversal has density
ratio $M_R((x,y_0),r)/M_R((x,y_1),r)$, tending to one in pair probability
by \eqref{eq:center}. Write $Q$ for the pair law and $a$ for the ratio.
Since the masses agree,
\[
              \int|1-a|\,dQ=2\int(1-a)_+\,dQ\longrightarrow0 ,
\]
the last integrand being bounded by one. Thus the
second center marginal differs from $\bar\sigma_T$ by vanishing total
variation. By Lusin approximation, $f(x,y_1)$ and $f(x,y_0)$ approach
one another in probability for any measurable map to a Polish space.
Use a compact set of continuity of arbitrarily large $\sigma$-measure
and the fact that $|y_1-y_0|\le Rr$. Applying this to $F$ shows that
the unscaled increment tends to the identity. In particular the
exceptional logarithm convention has vanishing cost and $rD_{z,r}(v)\to0$
in probability.

\paragraph{A common limit kernel.}
Use the Hilbert--Schmidt norm and compactify $\mathfrak{sl}_2$ radially by $\iota(D)=D/(1+\|D\|)$ into
the closed unit ball $K$. Attach the mark $\iota(D_{z,r}(v))$ to
this pair, identifying finite matrices with their images in $K$.
Integrate out $t$ and
extract limits for all rational $R$ and all charts on a common sequence
$T\to\infty$, testing by bounded measurable center functions times
continuous functions of velocity and mark. This follows from weak-star
compactness on a countable dense family of continuous tests on
$\overline B(0,R)\times K$ and separability of $L^1(\sigma)$.
Positivity and the Riesz theorem give probability kernels. Since the
center marginal is fixed, the limits also hold for tests in
$L^1(\sigma;C(\overline B(0,R)\times K))$ by simple approximation.
We do not use arbitrary measurable velocity tests before taking limits.
Discontinuities on sets of zero limiting velocity mass such as disk
boundaries can be handled by continuous upper and lower cutoffs.

The unmarked limit is $\sigma(dz)U_R(dv)$. For $R<S$, restricting the
$S$-sample to the $R$-disk gives the $R$-sample times $M_R/M_S\le1$,
which tends to $R^2/S^2$ in probability. The limits therefore have
a common conditional mark law $\kappa_z(v)$ for almost every $(z,v)$,
with respect to $\sigma(dz)\,dv$. Reversal gives
$\kappa_z(-v)=(D\mapsto-D)_*\kappa_z(v)$ by the center comparison above.
For rational $a>0$, sampling the $aR$-disk at radius $r$ is exactly
sampling the $R$-disk at radius $ar$, multiplying both velocity and
mark by $a$. Translation in $t$ changes the averages by a vanishing
endpoint error. Hence
\[
 \kappa_z(av)=(D\mapsto aD)_*\kappa_z(v).
\]
An invertible affine map acts at infinity by its linear part on
directions. In polar coordinates $v=\rho\theta$, undo the scaling by
$\rho$ on the marks. The resulting kernel is invariant under a dense
subgroup of translations of $\log\rho$, hence essentially constant
in that coordinate by local $L^1$ translation continuity, tested
against a countable dense family. Take the average of this
rescaled kernel over $0<\log\rho<1$ and extend by homogeneity. This
gives a measurable version valid also for positive factors depending
on the center. The reversal equality holds for almost every direction.
Use a Borel version on this angular space, defining the kernel
arbitrarily on any remaining null set of directions. All assertions
about the angular law are modulo angular null sets.

\paragraph{Localization of the kernel.}
Replacing $\sigma$ by a fixed probability $f\sigma$ leaves
$\kappa_z(v)$ unchanged at retained centers. Here is an integrated
estimate that also applies to singular laws. Let $a=Rr$ and let
$T_af$ be the conditional average of $f(x,y_1)$ over
$\overline B(y,a)$ with respect to $\rho_x$. Then
\[
             \int T_a|f|\,d\sigma\le16\int|f|\,d\sigma .
\]
Indeed, after exchanging $y,y_1$, partition $\overline B(y_1,a)$
into at most 16 pieces of diameter at most $a$ using squares of
side $a/2$. On each piece $Q$ of positive measure the denominator
$\rho_x(\overline B(y,a))$ is at least $\rho_x(Q)$, so its reciprocal
integrates to at most one there. Approximation of $f$ in $L^1(\sigma)$
by uniformly continuous bounded functions now gives
\[
 \int T_a(|f(x,\cdot)-f(x,y)|)(x,y)\,d\sigma(x,y)\longrightarrow0
       \quad(a\downarrow0),
\]
where $y$ inside the absolute value is held fixed in the average.
The new disk law $P_R^f$ satisfies
$(T_af)P_R^f=f(x,y+rv)P_R$ at almost every center with $f>0$,
by cancellation of the normalizing factor in the conditional law.
Hence, with the full variation norm,
\[
 f(x,y)\|P_R^f-P_R\|_{\rm var}
 \le 2T_a(|f(x,\cdot)-f(x,y)|)(x,y).
\]
This proves the assertion after time averaging, since the weight
on the center is admitted in the $L^1$ test space.

In particular, fix a positive arrow domain, restrict and normalize
the source law there, and give the image its pushforward. The latter
is absolutely continuous with respect to the target chart law by
quasi-invariance. We keep the same notation for these new laws, adding
a prime at the target. Since the base map $x\mapsto gx$ is injective,
$\rho'_{gx}=h_*\rho_x$ exactly for almost every $x$ by disintegration.
By further countable splitting we work away from poles with both
$h$ and $h^{-1}$ uniformly smooth and bi-Lipschitz on fixed-radius
neighborhoods on the two sides. All restrictions here are fixed
independently of $r$ and $T$, so the extracted limit kernels
remain valid for every such restriction.

\Needspace{5\baselineskip}
\proofmark{Exact increment at the image point}{sec6-trans}
\paragraph{Exact increment at the image point.}
We claim that for almost every $z$ and Lebesgue-almost every $v$,
\[
 \kappa_{kz}(Bv)=
 \big(D\mapsto B(D+[v\otimes\ell]_0)B^{-1}\big)_*\kappa_z(v).
 \tag{3}\label{eq:jet-cov}
\]
Put $s_r=1+r\ell(v)$ and $B_r=D_{y+rv}h$. Taking a difference
of the projective formula, differentiating it in $v$ and inverting
the resulting rank-one perturbation give the exact identities
\begin{align*}
 w_r&=\frac{h(y+rv)-h(y)}r=\frac{Bv}{s_r},\\
 B^{-1}B_r&=s_r^{-1}\big(I-r(v\otimes\ell)/s_r\big),
 & B_r^{-1}B&=s_r(I+r\,v\otimes\ell).
\end{align*}
Write $D=D_{z,r}(v)$. On the event where the local logarithm is valid,
the left factors $[A(x)]$ cancel at the two points and the relative
matrix at the target is represented by
\[
 B\exp(rD)B_r^{-1}
     \ \sim\ B\exp(rD)(I+r\,v\otimes\ell)B^{-1}
\]
with $\sim$ denoting equality up to scale.
For small $X,Y\in\mathfrak{sl}_2$ the smooth function
$\log(\exp X\exp Y)-X-Y$ vanishes on both axes, so its norm is
$O(\|X\|\|Y\|)$ by integration of its mixed derivative. Use
$X=rD$ and $Y=\log[I+r\,v\otimes\ell]=r[v\otimes\ell]_0+O(r^2)$
in the projective group. Thus at the \emph{actual} image point
\[
 D'_{kz,r}(w_r)=B(D+[v\otimes\ell]_0)B^{-1}
                    +O(r+r\|D\|).
\]
For bounded velocities the error tends to zero in pair probability,
as $rD\to0$ and the exceptional mass tends to zero. This also gives
vanishing error in the compactified coordinates. No moment estimate
on $D$ is required. Indeed the radial compactification satisfies
\[
  \|\iota(X+E)-\iota(X)\|\le 2\|E\|/(1+\|X\|).
\]
For $X=B(D+[v\otimes\ell]_0)B^{-1}$, the quantity $1+\|X\|$ is
bounded below by a positive multiple of $1+\|D\|$ on the chosen
compact ranges. Even an error $O(r+r\|D\|^2)$ would vanish in radial
coordinates because $r\|D\|\to0$ in probability. Replacing the argument $w_r$ of $D'$ by $Bv$
could move the sampled point off the support of the law.

\paragraph{Comparison by continuous tests.}
Fix a positive rational $S$. Choose a positive rational $R$ large
enough that for all small $r$ the preimage of the target disk of
radius $Sr$ lies in the source disk of radius $Rr$, and
$R>S\sup\|B^{-1}\|$ on the piece. Let $J(u,D')$ be continuous in
velocity and compactified mark, supported in $|u|<S$. Take a continuous
nonnegative $\chi(u)$ supported there with $\int\chi\,du=1$.
Extend both tests by zero outside the disk. Set
\[
 A_r(J)=\int J(w_r,D'_{kz,r}(w_r))\,dP_R,\qquad
 A'_r(J)=\int J(u,D'_{kz,r}(u))\,dP'_S.
\]
At almost every center, for all sufficiently small $r$,
$M_R(z,r)A_r(J)=M'_S(kz,r)A'_r(J)$ by pushforward, and likewise
for $\chi$.
Thus $A_r(J)A'_r(\chi)=A'_r(J)A_r(\chi)$ without division by a
random mass. By \eqref{eq:flat} and $w_r\to Bv$ uniformly on the
disk, in averaged $L^1$ we have
\[
 A'_r(\chi)\longrightarrow\frac1{\pi S^2},\qquad
 A_r(\chi)\longrightarrow\frac1{\pi R^2|\det B|}.
\]
For the latter convergence the family $v\mapsto\chi(Bv)$ admits
finite nets in the uniform norm on the disk since $B$ stays bounded.

Multiply the product identity by any bounded measurable center test
and average. The initial bounded interval of $t$ where the disk
inclusion may fail has negligible relative length.
The two $\chi$ factors can be replaced by their limits
since the other factors are bounded. In $A_r(J)$ use the computed
increment and replace $w_r$ by $Bv$ only in the continuous velocity
slot of $J$. The affine action on marks extends continuously to $K$
and depends continuously on the coefficients on compact ranges with
invertible linear part, so the center-dependent tests are admissible.
After passing to the limit, the substitution $u=Bv$ in the source
integral gives the same factor
$1/(\pi^2R^2S^2|\det B|)$ on both sides. Disintegration for a
countable determining family of $J$ proves \eqref{eq:jet-cov}
for $|Bv|<S$. Exhaust by rational $S$. By countability and
nonsingularity remove the saturation of the exceptional center sets.
For every remaining center the identities hold for all arrows and
almost every velocity, with no assertion at a prescribed velocity.

\Needspace{5\baselineskip}
\proofmark{Three increments at the same scale}{sec6-tri}
\paragraph{Three increments at the same scale.}
For a rational $R>0$ sample two neighbors $y_1=y_0+rv$ and $y_2=y_0+ru$
conditionally independently, with the additional symmetric cutoff
\[
 dQ_{R,T}=d\bar\sigma_T(z_0)\,P_R(z_0,r;dv)P_R(z_0,r;du)
              1_{\{|u-v|\le R\}},\qquad z_i=(x,y_i).
\]
This finite measure requires all three distances to be at most $Rr$.
Relative to the symmetric conditional product its density is the
symmetric cutoff divided by $M_R(z_0,r)^2$. Every permutation thus
changes the measure by a vanishing total variation error. Indeed,
if $z_i$ becomes the first center, the density ratio is
$a_i=(M_R(z_0,r)/M_R(z_i,r))^2$, whence by \eqref{eq:center}
\[
   \int|1-a_i|\,dQ_{R,T}=2\int (1-a_i)_+\,dQ_{R,T}\longrightarrow0
\]
since the first marginal before permutation is dominated by
$\bar\sigma_T$. Measurable center tests can be transferred to any vertex by
Lusin approximation, as each marginal is dominated by the original
center law up to vanishing total variation.

Set $w=u-v$ and write
\[
 D_1=D_{z_0,r}(v),\qquad D_2=D_{z_1,r}(w),\qquad
 D_3=D_{z_0,r}(u).
\]
Take further joint limits simultaneously for all rational $R$,
retaining the individual radial coordinates $d_i=\iota(D_i)$ and
also $t_i=D_i/(1+\max_j\|D_j\|)$. The same compactness argument
applies to these finite measures since the center marginal is
dominated by $\sigma$ after time averaging. The unmarked limit is
\[
   \sigma(dz_0)\,
   \frac{1_{\{|v|,|u|,|u-v|\le R\}}\,dv\,du}{(\pi R^2)^2}.
\]
Indeed, before the cutoff the product of the two disk laws converges
weakly in probability to $U_R\otimes U_R$, and the cutoff boundary
has zero mass in that limit.

To identify the first mark given the center and both velocities,
again omit the cutoff. Test against
$J(z_0,v,d_1)\psi(u)$ with $J$ bounded, measurable in $z_0$ and
continuous in the remaining variables, and $\psi$ continuous. The
error of replacing the last factor by its $U_R$-average after
integration is at most
\[
 \|J\|_\infty\int |P_R\psi-U_R\psi|\,d\bar\sigma_T\longrightarrow0 .
\]
This follows from conditional independence at fixed center and time
and the unmarked convergence. Products determine the joint marginal,
and continuous cutoffs restore the restriction $|u-v|\le R$.
The same argument applies to the third mark. For the second, cycle
the vertices from $012$ to $120$, which changes $(v,u)$ to
$(u-v,-v)$ with absolute Jacobian one and leaves the cutoff unchanged.
The variation estimate and transfer of center tests give the first
mark formula at this new vertex. Thus the conditional marginal laws
of the three marks, given $z_0,v,w$, are respectively
\[
       \kappa_{z_0}(v),\qquad\kappa_{z_0}(w),\qquad
       \kappa_{z_0}(v+w).
\]
Increasing $R$ gives a coupling for almost every $(v,w)$ at almost
every center. The three marks may be dependent.

\paragraph{A closed relation including infinite marks.}
For every edge $rD_i\to0$ in measure by the pair estimate and
permutation. Outside a set of vanishing mass the group increments
multiply, so the mixed derivative bound gives
\[
 \frac{\|D_3-D_1-D_2\|}{1+\max_j\|D_j\|}
 \le \frac{Cr\|D_1\|\|D_2\|}{1+\max_j\|D_j\|}
 \le Cr\min(\|D_1\|,\|D_2\|)\longrightarrow0
\]
in measure. Put $m=\max_i\|d_i\|$. In the joint limit we thus have
the closed relations
\[
 (1-\|d_i\|)t_i=(1-m)d_i,\qquad t_i\wedge d_i=0,\qquad
 \max_i\|t_i\|=m,\qquad t_3=t_1+t_2 .
\]
The first three hold identically before the limit. When $m<1$ we
have $t_i=(1-m)D_i$, so $D_3=D_1+D_2$. When $m=1$, finite marks have
$t_i=0$, while each remaining $t_i$ is parallel to its boundary
direction and at least one has norm one. The infinite directions
are therefore linearly dependent, even if some coefficients vanish.

Let \(\nu_z(v)\) denote the restriction of \(\kappa_z(v)\) to infinity, pushed to \(\mathbb P(\mathfrak{sl}_2)\), and put \(q_z(v)=\|\nu_z(v)\|\). These depend only on the unoriented line of \(v\). The law of the three lines of $v,w,v+w$
under the disk cutoff has the same null sets as product angular
measure. To check this, use slope coordinates $v=a(1,s)$,
$w=b(1,t)$ and let $q$ be the slope of $v+w$. Off the diagonals,
\[
 b=a\,\frac{q-s}{t-q},\qquad
 \left|\det\frac{\partial(v,w)}{\partial(a,s,t,q)}\right|
  = |a|^3\frac{|s-t|\,|s-q|}{|t-q|^3}.
\]
This is positive for $a\ne0$ and sufficiently small $|a|$ puts all
three velocities in the disk. The excluded coincidences and vertical
directions are null. Thus three positive angular measure conditions
can be imposed simultaneously while retaining the almost-everywhere
coupling conclusions.

\Needspace{5\baselineskip}
\proofmark{Exclusion of infinite increments}{sec6-inf}
\paragraph{Exclusion of infinite increments.}
Suppose $q_z(v)>\delta>0$ on a positive measure set of pairs $(z,v)$. Work on
the invariant positive set of $z$ for which $A_z=\{[v]:q_z(v)>\delta\}$
has positive angular measure. For a line $l$ let $N_l$ be the projective
nilpotent matrix with image and kernel both $l$. Using a compatible
metric $d\le1$ on $\mathbb P(\mathfrak{sl}_2)$ put
\[
 a_z(l)=\operatorname*{ess\,inf}_{[v]\in A_z}
          \int d([D],N_l)\,d\nu_z(v)([D]).
\]
This is measurable by integrating indicators of strict sublevel sets in
$[v]$, and continuous in $l$ since its oscillation between $l,l'$ is at
most $d(N_l,N_{l'})$. Its zero set is equivariant. The affine correction
in \eqref{eq:jet-cov} disappears at infinity, $[v]\mapsto[Bv]$ preserves
the angular measure class, and conjugation by $B$ carries $N_l$ to $N_{Bl}$.
The conjugation and its inverse are uniformly continuous on the compact
projective space. Thus integrals of distance tending to zero still tend
to zero after transport, by splitting at a small distance threshold
and using masses at most one.

There are at most two zeros almost everywhere. Otherwise choose three
distinct zeros $l_i$. The $N_{l_i}$ are linearly independent as projective
directions. Representatives are $u_i u_i^{\mathsf T}J$, with $u_i$ spanning
$l_i$ and $J$ the standard alternating matrix. After a basis change the
three lines are represented by $(1,0),(0,1),(1,1)$, whose symmetric squares
are independent. Choose neighborhoods $O_i$ of these directions such
that any three representatives, one from each, are independent. By the
definition of $a_z$ there are positive angular subsets of $A_z$ on which
$\nu_z(v)(O_i^c)<\delta/4$, one subset for each $i$. Choose the directions
of $v,w,v+w$ in these three sets as above. The first increment is infinite
with probability greater than $\delta$. With probability at most
$3\delta/4$ some infinite increment misses its designated neighborhood.
Hence with positive probability the nonempty set of infinite increments
has independent directions. This contradicts the signed sum relation.

A nonempty zero set on a positive part would give the forbidden
equivariant probability by uniform counting on that finite set. The field
is measurable, since intersection of the zero set with a compact interval
is detected by taking a minimum there. Thus $\min_l a_z(l)>0$ almost
everywhere. Choose a positive measure set $E$ where this minimum is at least
$\epsilon>0$.

Fix one typical $z\in E$ and average $\nu_z(v)$ over $[v]\in A_z$ using
normalized angular measure on that set, giving a fixed measure $\xi_z$
of mass at most one. For every outgoing return to $E$ and every line $u$
we have
\[
       \int d([\operatorname{Ad}(B)D],N_u)\,d\xi_z([D])\ge\epsilon.
\]
Indeed the transported directions belong to $A_{kz}$ almost everywhere,
the projective map preserves angular null sets, and the corresponding
lower bound holds at the target. Here $\xi_z$ is fixed throughout.
The normalized angular averages themselves need not be equivariant. For each of infinitely many distinct
limiting least expanded input lines $l$ choose a sequence $B_j$ of such
returns with condition numbers tending to infinity, least expanded input
lines tending to $l$ and most expanded output lines tending to some $u$.
Outside $H_l=\{[D]:Dl\subset l\}$ the integrand tends to zero.
In singular vector coordinates the upper right entry of $D$ has absolute
value bounded away from zero before multiplication by the condition
number. The diagonal entries stay bounded and the lower left contracts.
Dominated convergence off $H_l$ gives $\xi_z(H_l)\ge\epsilon$ since
$d\le1$. This holds for infinitely many $l$ with the same measure.
Yet a nonzero traceless matrix preserves
at most two lines, so any finite sum of these masses is at most two.
Thus $\kappa_z(v)$ gives zero mass to infinity for almost every
$(z,v)$.

\Needspace{5\baselineskip}
\proofmark{A tail bound uniform in velocity}{sec6-tail}
\paragraph{A tail bound uniform in velocity.}
Put $P_0=\overline B_2(0,1)$. For almost every $z$, apply the
finite coupling to $a=b+(a-b)$. If the sum has norm greater than
$2n$, at least one summand has norm greater than $n$. Integrate
this inequality of marginal probabilities over $b\in P_0$, using
$a-b\in2P_0$ when $a\in P_0$. By Fubini, for every integer $n\ge1$,
\[
 \operatorname*{ess\,sup}_{a\in P_0}
    \kappa_z(a)\{\|D\|>2n\}
 \le C_n(z):=\frac{2}{|P_0|}
    \int_{2P_0}\kappa_z(b)\{\|D\|>n\}\,db
 \longrightarrow0 .
\]
The limit follows by dominated convergence. The essential supremum
allows the bound to be used on every nondegenerate ellipse inside
$P_0$, even along a sequence with aspect ratios tending to infinity.

\paragraph{The essential linear span.}
Sample $v$ uniformly in $P_0$ and $D$ from $\kappa_z(v)$.
Use fixed orthonormal coordinates and set
\[
 X_0=(v,D),\qquad
 H_z=\mathbb E_z\frac{X_0X_0^{\mathsf T}}{1+\|X_0\|^2},\qquad
 S_z=\operatorname{im}H_z\subset\mathbb R^2\oplus\mathfrak{sl}_2 .
\]
The orthogonal complement of $S_z$ consists of the vectors defining
linear functionals that vanish on $X_0$ almost surely. Thus $S_z$ is the essential linear span, measurable and
unchanged when the sampling disk is enlarged or reduced about zero
by homogeneity. Any nondegenerate ellipse centered at zero
contains a smaller disk and lies inside a larger one, so gives
the same span. Hence $S_{kz}=\mathcal T S_z$ by
\eqref{eq:jet-cov}, where
\[
  \mathcal T(v,D)=\big(Bv,\ B(D+[v\otimes\ell]_0)B^{-1}\big).
\]
The vertical space $W_z=S_z\cap(0\oplus\mathfrak{sl}_2)$ transforms by
conjugation. In dimensions one or two either $W_z$ or its orthogonal
complement for the nondegenerate invariant pairing
$(D,E)\mapsto\operatorname{tr}(DE)$ gives an equivariant projective
traceless matrix. Its real eigenlines give a uniform probability when
present. Otherwise normalize it to a complex structure up to sign.
The angular probability of its conformal class is canonical because all
Hermitian metrics in complex dimension one are proportional. Either
case is excluded by the no-field hypothesis.

The first projection of $S_z$ is surjective since $v$ has the disk
law. Thus vertical dimension three would make $S_z$ the whole space. If this occurs on a positive
set, choose $\eta>0$ and one integer $n$ such that on a positive
subset $E_0$ we have both $H_z\ge\eta I$ and $C_n(z)<\eta/2$.
Use returns with both ends in $E_0$ and with singular values
$\alpha\ge\beta$ of $B$ satisfying $c=\alpha/\beta\to\infty$.
Reverse each arrow if necessary. Since
$\min(\beta,1/\alpha)\le c^{-1/2}$, in the chosen orientation
$\beta\le c^{-1/2}$, with both ends still in $E_0$.

Let $L=\mathcal T/\alpha$. On the vertical space the conjugation
has norm $c$ in Hilbert--Schmidt norm, as seen on the matrix unit
$E_{12}$ in a right singular basis. Thus
$\|L\|\ge c/\alpha=1/\beta\ge\sqrt c$.
For a return $z\to z'=kz$, the first coordinate of $LX_0$ is
$Bv/\alpha\in P_0$, and conditionally on $v$ its second coordinate
has law $\kappa_{z'}(Bv/\alpha)$ by \eqref{eq:jet-cov} and homogeneity.
The transformed velocities have an absolutely continuous law for
each such $B$. The tail bound applies without a uniform density
bound. For a top right singular unit vector $e$ of $L$,
\[
 \eta\le e^{\mathsf T}H_z e
 \le\mathbb E_z\min\{1,\|LX_0\|^2/\|L\|^2\}
 \le (1+4n^2)/c+C_n(z') < (1+4n^2)/c+\eta/2.
\]
Indeed $\|LX_0\|\ge\|L\|\,|\langle X_0,e\rangle|$ and the second
coordinate exceeds $2n$ in norm with probability at most $C_n(z')$.
This contradicts $c\to\infty$, even if the source changes with the
orientation of each return.

It follows that $W_z=0$. The span is the graph of a linear map
$D_z:\mathbb R^2\to\mathfrak{sl}_2$. Its matrix is measurable, for example by multiplying
the lower left block of $H_z$ by the inverse of its upper left
block. The latter is positive definite by the velocity law.
Thus $\kappa_z(v)=\delta_{D_z(v)}$ almost everywhere. Homogeneity extends the conclusion
from $P_0$ to all disks. The transport identity now holds for every
velocity by linearity, first on a common conull set of centers and
then for all arrows there after discarding the saturation of the
exceptional set.

\Needspace{5\baselineskip}
\proofmark{Constructing the complementary plane}{sec6-compl}
\paragraph{Constructing the complementary plane.}
Define the covector
\[
 \alpha_z(u)=\tfrac23\operatorname{tr}\big(v\mapsto D_z(v)u\big).
\]
For fixed $u$, \eqref{eq:jet-cov} yields
\[
 B^{-1}D_{kz}(Bv)Bu=D_z(v)u+\ell(u)v-\tfrac12\ell(v)u .
\]
The left side as a function of $v$ is conjugate to
$v'\mapsto D_{kz}(v')Bu$. Taking traces gives
\[
 \tfrac32\alpha_{kz}(Bu)
 =\tfrac32\alpha_z(u)+\operatorname{tr}
     \big(v\mapsto \ell(u)v-\tfrac12\ell(v)u\big)
 =\tfrac32(\alpha_z(u)+\ell(u)).
\]
In homogeneous coordinates let $f_z$ be the linear functional
specified by $f_z(y,1)=1$ and $f_z(v,0)=-\alpha_z(v)$.
Then $C_z=\ker f_z$ complements $y$. Indeed, writing $d_h=by+d$,
\[
 h(v,0)=d_h\big((Bv,0)+\ell(v)(hy,1)\big),
 \qquad h(y,1)=d_h(hy,1)
\]
where $hy$ on the right denotes the affine image. Thus
$f_{kz}h=d_h f_z$ and $C_{kz}=hC_z$.

\paragraph{Duality.}
Apply the plane construction to $Z^{\mathsf T}$ on $V^*$ with
acting pair $(h^{-\mathsf T},g^{-\mathsf T})$. The endpoints become
$(y^\perp,x^\perp)$, where $\perp$ denotes annihilator. The induced
isomorphism becomes the dual of $V/y\to x$ under the canonical
identifications. This bijective fiber map preserves pure atomicity
of the conditional laws. A line $[\varphi]\in\mathbb P(y^\perp)$
gives the line $Z(\ker\varphi)\subset x$ equivariantly, so a field
on any positive invariant part would pull back to a forbidden field.
The needed conditional law now comes from $x$ given $y$.
Annihilation identifies the plane space with the dual projective plane
in smooth coordinates. Under such a coordinate change the derivative
sends Lebesgue measure to a constant multiple of itself, and unit-ball
normalization cancels the constant in \eqref{eq:flat}.
The annihilator of the resulting plane complementary to $x^\perp$
is the desired line $L_z$ complementary to $x$.

The two constructions can be used on a common invariant conull set.
In fact two distinct equivariant complements to $y$ would intersect
in a line projecting nontrivially to $V/y$, hence would give a line
in $x$ via $p$. Two distinct complements to $x$ would span a plane
meeting $x$ in a line. The sets of disagreement are invariant, so
both choices are essentially unique. Only their existence is needed.
\end{proof}

\Needspace{10\baselineskip}
\section{Mass at one scale and truncated coefficient bounds}\label{sec:count}

We use a ball estimate at one radius for each $T$. The estimate can
hold on a different large set at each scale. We first compare the
resulting coefficients with integrals against smooth volume. Two
different counts then give the same bound on a sum of squares.

Put $G=\mathrm{SL}_3(\mathbb R)$ and $\Lambda=\Gamma\times\Gamma$.
Write $\pi_4([Z])=(X,Y)=(\operatorname{im}Z,\ker Z)$ and
$\pi_7([Z])=[Z]$. On the target of $\pi_4$ let $m_4$ be the product
of the rotation-invariant probabilities. On $\mathcal R$ extend
$m_4$ by Haar measure in the fiber of projective isomorphisms
$p:\mathbb R^3/Y\to X$, identified with $\mathrm{PGL}_2(\mathbb R)$
in orthonormal frames. This gives a smooth positive measure $m_7$,
independent of the frames. Indeed, conjugation on two-by-two matrices
has determinant one and fixes the scalars, so the projective group is
unimodular. The left and right changes of frame preserve Haar measure.
The dimensions are $2+2=4$ and $2+2+3=7$. We use projective distances
obtained by minimizing the distance between unit representatives over
their signs, with the Euclidean norm on vectors and the Frobenius norm
on matrices. Use the maximum distance on the product of the two
projective planes. These metrics are locally bi-Lipschitz equivalent
to smooth chart metrics.

\proofmark{Lemma 7.1. Finite-scale criterion}{mark:lem:count}
\begin{lemma}[Finite-scale criterion]\label{lem:count}
Let $U$ be a separable unitary representation of $\Lambda$ covariant
with a projection-valued measure $P$ on $\mathcal R$ for the action
$(g,h)[Z]=[gZh^{-1}]$, with $P(\mathcal R)=I$. Let $\mu$ be a
probability having the same null sets as $P$. Fix $d=4$ or $7$.
Suppose that for each compact set $K$ in a chart of $\mathcal R$
there are measurable sets $F_T\subset K$ such that
\[
 \mu(K\setminus F_T)\longrightarrow0,\qquad
 \sup_u\mu\big(F_T\cap\pi_d^{-1}\overline B(u,e^{-T})\big)
           \le e^{-dT+o(T)}. \tag{M}\label{eq:mass}
\]
For $d=4$ also assume measurable equivariant choices at $z=[Z]$ of a
line $L_z$ complementary to $X$ and a plane $Q_z$ complementary to $Y$.
Both may depend on all of $z$. Then $U\prec\lambda_\Lambda$.
\end{lemma}

\begin{proof}
For $d=4$ use the map
\[
 \iota(z)=(z,L_z,Q_z)
\]
to the space $\mathcal E$ of rank-two projective maps with the two
indicated complements. The action sends these complements to $gL_z$
and $hQ_z$. In particular $\iota$ retains $p$. For $d=7$ let $\iota$
be the identity on $\mathcal R$. By covariance and the condition on
null sets, $\mu$ is quasi-invariant. We can work on a common invariant
conull set where equivariance holds for every group element.

\paragraph{Test vectors and cutoffs.}
For a vector $\zeta$ write $\mu_\zeta(E)=\|P(E)\zeta\|^2$.
Use unit vectors $\xi$ for which $\mu_\xi\le M\mu$ for some $M<\infty$,
$\mu_\xi$ is carried by a compact chart set $K$, and
$\iota_*\mu_\xi$ is carried by a compact set $C_*$. These vectors have
dense linear span. Indeed $\mu_\zeta\ll\mu$, and spectral restriction
to $\{d\mu_\zeta/d\mu\le j\}$ approximates $\zeta$ as $j\to\infty$.
Partition $\mathcal R$ into Borel pieces inside a countable cover by
compact chart sets. Further restrict to inverse images under $\iota$
of an increasing compact exhaustion of its target. Such an exhaustion
exists since the complement conditions are open. This uses only
measurability of $\iota$.

Fix one such $\xi$ and $M,K,C_*$ throughout the argument. Put
$r=e^{-T}$ and take the same $F_T$ from \eqref{eq:mass} for all
group elements. Write
\[
 \xi_T=P(F_T)\xi,\qquad
 D_T=\max\left\{1,r^{-d}\sup_u
    \mu\big(F_T\cap\pi_d^{-1}\overline B(u,r)\big)\right\}.
\]
Then $\log D_T=o(T)$ and
$\|\xi-\xi_T\|^2\le M\mu(K\setminus F_T)\to0$. We keep $U$ fixed
and leave $\xi_T$ unnormalized. Neither $K$ nor $F_T$ needs to be
invariant.

The measure $\eta_T=(\pi_d)_*\mu_{\xi_T}$ is carried by the fixed
compact set $C=\pi_d(K)$. For any Borel $E\subset C$, write $E^r$
for its open $r$-neighborhood. For all large $T$,
\[
         \eta_T(E)\lesssim M D_T\,m_d(E^r).
\]
In fact a maximal $r$-separated family in $E$ is finite and its
closed $r$-balls cover $E$. Each ball has $\eta_T$-mass at most
$M D_T r^d$. The open half-radius balls are disjoint, lie in $E^r$,
and each has $m_d$-volume at least $c_C r^d$ by smoothness and
compactness. The neighborhood enlargement allows $\eta_T$ to be
singular. Implicit constants below are independent of $T$, the group
elements and the shell indices.

\paragraph{Comparison with smooth volume.}
For an invertible map $A$ between Euclidean spaces put
$L(A)=\log(\|A\|\|A^{-1}\|)$ using operator norms. This is
subadditive under composition, unchanged by nonzero scaling, inversion
or taking adjoints. Put $\ell(s)=L(g)+L(h)$ for $s=(g,h)$.
For a unit normal $n$ to $X$ and a unit vector $y$ in $Y$, write
$D_g(X)=\|g^{-\mathsf T}n\|$ for the area expansion of $g|_X$.
In both dimensions $m_d(sE)=\int_E J_s\,dm_d$, where
\[
 J_s=\|g^{-\mathsf T}n\|^{-3}\|hy\|^{-3}
     =D_g(X)^{-3}D_{h^{-\mathsf T}}(Y^\perp)^{-3}.
\]
Indeed $v\mapsto Av/\|Av\|$ on $S^2$ has Jacobian
$|\det A|/\|Av\|^3$ by polar coordinates. The plane transforms by
the inverse transpose on normals. For $d=7$ the fiber map is
$p\mapsto ApB^{-1}$, where $A=g|_X$ and $B$ is induced by $h$ on the
quotient. Integrating first in the fiber shows that its Haar measure
contributes no additional factor.

Fix a compact neighborhood $C'$ of $C$ in the target of $\pi_d$,
away from rank one when $d=7$. For $\ell(s)\le T/3$ and $q\in\mathbb Z$
put
\[
 \begin{aligned}
 S_q&=C\cap s^{-1}C\cap\{q\le\log J_s<q+1\},\\
 E_q&=C'\cap s^{-1}C'\cap\{|\log J_s-q|\le3\}.
 \end{aligned}
\]
Uniformly in this range, for all sufficiently large $T$,
\[
                 (S_q)^r\subset E_q,\qquad
                 (sS_q)^r\subset sE_q.
\]
To see this, normalization of unit representatives gives a Lipschitz
constant at most $2e^{L(A)}$ for the projective map of $A$. For
$Z\mapsto gZh^{-1}$ the condition number is $e^{\ell(s)}$ by singular
value decomposition. On unit vectors the function $\log\|Av\|$ has
Lipschitz constant at most $e^{L(A)}$. The endpoint maps are smooth
on the rank-two stratum near $C$. Thus both the image displacement
and the oscillation of $\log J_s$ on an $r$-ball centered in $S_q$
are $O_C(e^{\ell(s)}r)=O_C(e^{-2T/3})$. The two centers lie in $C$
before and after applying $s$. This proves the first inclusion. At a
center in $sS_q$ use the same estimates for $s^{-1}$ and the identity
$\log J_s(s^{-1}v)=-\log J_{s^{-1}}(v)$ to obtain the second.

Write $P_d(E)=P(\pi_d^{-1}E)$ and
$I_s(T)=|\langle U_s\xi_T,\xi_T\rangle|$. Covariance and the
orthogonal partition of $sC\cap C$ by the $sS_q$ give
\[
 \langle U_s\xi_T,\xi_T\rangle
    =\sum_q\langle U_sP_d(S_q)\xi_T,P_d(sS_q)\xi_T\rangle .
\]
Consequently, with $H_d(s)=\int_{C'\cap s^{-1}C'}\sqrt{J_s}\,dm_d$,
\begin{align*}
 I_s(T)&\le\sum_q\sqrt{\eta_T(S_q)\eta_T(sS_q)}\\
 &\lesssim M D_T\sum_q\sqrt{m_d(E_q)m_d(sE_q)}
 \lesssim M D_T H_d(s).
\end{align*}
Indeed each square root in the second sum is bounded by
$e^{(q+3)/2}m_d(E_q)\le e^3\int_{E_q}\sqrt{J_s}\,dm_d$, and the
sets $E_q$ have multiplicity at most seven. The comparison holds
for arbitrary spectral multiplicity.

\Needspace{5\baselineskip}
\proofmark{Two counts for each shell}{sec7-count}
\paragraph{Two counts for each shell.}
Our goal is
\[
 S_T(\xi_T):=\sum_{\ell(s)\le T/3} I_s(T)^2\le e^{o(T)}.
 \tag{S}\label{eq:truncated}
\]
For nonnegative integers $m,n$, let $S_{m,n}$ consist of the
$s=(g,h)\in\Lambda$ with $m\le L(g)<m+1$ and $n\le L(h)<n+1$.
Each shell is finite since $\|g\|\le e^{2L(g)/3}$ by determinant
one. Let $B_{m,n}$ bound $I_s(T)$ on the part of this shell with
$\ell(s)\le T/3$. For $z_*\in C_*$ count the returns of this one
point, and set
\[
 N_{m,n}=\sup_{z_*\in C_*}\#\{s\in S_{m,n}:sz_*\in C_*\}.
\]
The measure $\gamma_T=\iota_*\mu_{\xi_T}$ has mass at most one.
For $A_s=C_*\cap s^{-1}C_*$ we have $sA_s=A_{s^{-1}}$. Applying
covariance to $P(\iota^{-1}(\,\cdot\,))$ on the two supports gives
$I_s(T)\le\sqrt{\gamma_T(A_s)\gamma_T(A_{s^{-1}})}$.
By Cauchy--Schwarz and inversion symmetry of the shell,
\[
 \sum_{s\in S_{m,n}}I_s(T)
 \le\sum_{s\in S_{m,n}}\gamma_T(A_s)
 =\int_{C_*}\#\{s\in S_{m,n}:sz_*\in C_*\}\,d\gamma_T(z_*)
 \le N_{m,n}.
\]
The linear sum here can extend over the entire shell, even when the
coefficient bound only applies on its truncated part. Thus
\[
 \sum_{\substack{s\in S_{m,n}\\ \ell(s)\le T/3}}I_s(T)^2
 \le\min\{\#S_{m,n}\,B_{m,n}^2,\ N_{m,n}B_{m,n}\}.
 \tag{4}\label{eq:shell}
\]
We use the second term in dimension four and the first in dimension
seven.

\paragraph{The volume factors in the counts.}
For $j=2,3$ write a singular value decomposition in
$\mathrm{SL}_j(\mathbb R)$ as $kDk'$ with $k,k'$ rotations,
$D=\operatorname{diag}(e^{t_1},\ldots,e^{t_j})$,
$t_1\ge\cdots\ge t_j$ and $\sum_i t_i=0$. The Haar density in
the $t$ variables is proportional to
$\prod_{i<b}\sinh(t_i-t_b)$ on this chamber. Indeed, removing
the rotations and translating the differential back by $D^{-1}$
sends the two infinitesimal rotations in each $(i,b)$ plane to
the off-diagonal pair
\[
 (x,y)\longmapsto
       (e^{t_b-t_i}x+y,\,-e^{t_i-t_b}x-y).
\]
Its absolute determinant is $2\sinh(t_i-t_b)$. The diagonal
differential is constant. Conjugation preserves volume on the
traceless matrices, so these computations use bi-invariant volume.
Distinct singular values give constant finite sign multiplicity,
and repeated singular values form a null set by the discriminant.
For $j=2$ the density is therefore proportional to $\sinh t\,dt$
with $t=t_1-t_2$. The determinant $-1$ component of the group
$|\det A|=1$ has the same formula by a fixed reflection.

\Needspace{5\baselineskip}
\proofmark{Dimension four}{sec7-4}
\paragraph{Dimension four.}
Let $a\ge b\ge c>0$ be the singular values of $g$, with $abc=1$.
For normalized area $\sigma$ on $S^2$, put
$F(u)=\sigma\{v:\|gv\|\le u\}$. In right singular coordinates
$F(u)\le u/a$ by the uniform distribution of the first coordinate.
If $u<b/2$, the projection onto the first two coordinates has
bounded density on the rectangle $|v_1|\le u/a$, $|v_2|\le u/b$,
so $F(u)\lesssim u^2/(ab)$. Hence
\begin{align*}
 \Phi(g):=\int_{S^2}\|gv\|^{-3/2}\,d\sigma(v)
 &=\tfrac32\int_0^\infty F(u)u^{-5/2}\,du\\
 &\lesssim \frac{1}{ab}\int_0^{b/2}u^{-1/2}\,du
           +\frac1a\int_{b/2}^\infty u^{-3/2}\,du
 \lesssim \frac{1}{a\sqrt b}=e^{-L(g)/2}.
\end{align*}
We have $H_4(s)\le\Phi(g^{-\mathsf T})\Phi(h)$ by enlarging
the domain of integration to the full endpoint space. Thus we
can take $B_{m,n}=C_0 M D_T e^{-(m+n)/2}$ for a fixed $C_0$.

To count returns we work on $\mathcal E$, retaining the full map
and both complements. Take $Z_0=\operatorname{diag}(1,1,0)$ with
complementary line $\mathbb R e_3$ and complementary plane
$\langle e_1,e_2\rangle$. The action of $G^2$ is transitive and
has local continuous lifts. Indeed, near any point choose a
representative $Z$, a basis $q_1,q_2$ of the complementary plane,
and nonzero $y\in Y$, $v\in L_z$, all continuously. Divide the
last columns of
\[
 h=(q_1,q_2,y),\qquad g=(Zq_1,Zq_2,v)
\]
by their respective determinants. This gives $g,h\in G$ and
$gZ_0h^{-1}=Z$ with the prescribed complements. Finitely many
relatively compact pieces of these local lifts give a compact
$K_0\subset G^2$ whose image contains $C_*$.

At the standard point both factors preserve the splitting. With
$i(A)=\operatorname{diag}(A,(\det A)^{-1})$, the stabilizer is
\[
 H=\{(i(A),i(B)):A,B\in\mathrm{GL}_2(\mathbb R),\ [A]=[B]\}.
\]
The common projective class comes from retaining $[Z_0]$. Write
$A=e^u M_0$, $B=\epsilon e^v M_0$ with $|\det M_0|=1$,
$\epsilon=\pm1$. These are direct product coordinates on $H$.
If $M_0$ has singular values $e^{t/2},e^{-t/2}$, the logarithms
for $i(A)$ are $u+t/2,u-t/2,-2u$. Therefore
\[
 L(i(A))=\max\{t,3|u|+t/2\},\qquad
 L(i(B))=\max\{t,3|v|+t/2\}.
\]

Fix $z_*=kH$ with $k\in K_0$. For $s\in S_{m,n}$ returning this
point to $C_*$ we have $s=k'h_0k^{-1}$ with $k'\in K_0$, $h_0\in H$.
By subadditivity its stabilizer factor $h_0$ belongs to the set
$H_{m,n}$ defined by
\[
 t\le\min(m,n)+C_1,\qquad 3|u|\le m+C_1,\qquad 3|v|\le n+C_1,
\]
where $C_1$ is uniform over $K_0$. For a fixed relatively compact
open identity neighborhood $W_0$ in $H$, left multiplication by
$W_0$ increases these bounds by at most a constant. The two scalar
directions have Haar measure $du\,dv$, and there is just one
factor $\sinh t\,dt$. Thus
\[
 \operatorname{vol}_H(W_0 H_{m,n})
       \lesssim (1+m)(1+n)e^{\min(m,n)}.
\]
Take a maximal disjoint family $W_0 h_i$ with $h_i\in H_{m,n}$.
Right invariance bounds its size by a constant times the last
estimate, and $W_0^{-1}W_0 h_i$ cover $H_{m,n}$. Each returning
element lies in some $D h_i k^{-1}$, with $D=K_0W_0^{-1}W_0$.
Any two lattice elements $s,s_0$ in the same right translate
satisfy $ss_0^{-1}\in\Lambda\cap DD^{-1}$. This finite set gives
a uniform bound per translate because $k$ was fixed. Taking the
supremum over $z_*$ now gives
\[
 N_{m,n}\lesssim(1+m)(1+n)e^{\min(m,n)}.
\]
The second term of \eqref{eq:shell} is therefore at most a constant
times $M D_T(1+m)(1+n)e^{-|m-n|/2}$. Summing the geometric factor
in $n$ for each $m$ yields $S_T(\xi_T)\lesssim M D_T(1+T)^3$,
which proves \eqref{eq:truncated} in dimension four.

\Needspace{5\baselineskip}
\proofmark{Dimension seven}{sec7-7}
\paragraph{Dimension seven.}
For fixed endpoints write $p'=ApB^{-1}$ in the fiber as above.
For the following angular estimate alone, rescale $A,B,p$ to
absolute determinant one. Their product $p'$ then has the same
normalization. The condition numbers are unchanged, and the
Jacobian $J_s$ continues to use the original area expansions. If
the source and target lie in $C'$, compactness puts $p,p'$ in a
common set
\[
 K_R=\{[p]: |\det p|=1,\ \|p\|\le R\}
\]
for a fixed $R\ge1$, in any orthonormal frames. In particular
$\|p^{-1}\|\le R$.

Let $\alpha=L(A)$ and $\beta=L(B)$. Take a top input singular
unit vector $v$ of $B^{-1}$, put $w=e^{-\beta/2}B^{-1}v$, and
take a top input singular unit vector $e$ of $A$. These choices
also work for repeated singular values. Since $w$ is a unit vector,
\[
 e^{\alpha/2}|\langle pw,e\rangle|
   \le\|Apw\|=e^{-\beta/2}\|p'v\|
   \le R e^{-\beta/2},\qquad
 \|pw\|\ge R^{-1}.
\]
The sine of the angle between $[pw]$ and $e^\perp$ is at most
$u=\min\{1,R^2 e^{-(\alpha+\beta)/2}\}$. The full compact set
$K_R$ is invariant under left rotations. Thus the pushforward of
Haar measure restricted to $K_R$ by $[p]\mapsto[pw]$ is its
total mass times the uniform angular probability. The permitted
fraction is at most $(2/\pi)\arcsin u\le u$. This bounds the
Haar volume of allowed fiber points by
$O_R(e^{-(\alpha+\beta)/2})$. The enlargement to $K_R$ is what
justifies the uniform angular law.

The inverse dual of the original quotient map $B$ identifies with
$h^{-\mathsf T}|_{Y^\perp}:Y^\perp\to(hY)^\perp$, of the same
logarithmic condition number. Integrating the fiber bound against
$\sqrt{J_s}$ on the endpoints gives $H_7(s)\lesssim J(g)J(h^{-\mathsf T})$
with
\[
 J(g)=\int D_g(X)^{-3/2}e^{-L(g|_X)/2}\,dX
     =\int\frac{dX}{D_g(X)\|g|_X\|}.
\]
The last identity uses $D_g(X)=a_X b_X$ for the singular values
$a_X\ge b_X$ of the unscaled restriction. In right singular
coordinates of $g$, write the normal to $X$ as $n$ and put
$\rho=(n_2^2+n_3^2)^{1/2}$, $n_3=\rho\sin\theta$,
$\delta=c/a=e^{-L(g)}$. Then
\[
 D_g(X)\ge c^{-1}\max(|n_3|,\delta),\qquad
 \|g|_X\|\ge a\max(\rho,\delta).
\]
For the second estimate the projection of the first singular
axis onto $X$ has length $\rho$, and the least singular value is
$c$. For $\rho\le\delta$ the angular integral below is $2\pi/\delta$.
Otherwise $\sin\theta\ge 2\theta/\pi$ in the first quadrant gives
\[
 \int_0^{2\pi}\frac{d\theta}{\max(\rho|\sin\theta|,\delta)}
 \lesssim\frac{1+|\log\delta|}{\max(\rho,\delta)}.
\]
Using the area element proportional to
$\rho\,d\rho\,d\theta/\sqrt{1-\rho^2}$, we obtain
\[
 J(g)\lesssim\delta(1+L(g))
       \int_0^1\frac{\rho\,d\rho}{\max(\rho,\delta)^2\sqrt{1-\rho^2}}
       \lesssim (1+L(g))^2e^{-L(g)}.
\]
Indeed the integral up to $\delta$ is
$(1-\sqrt{1-\delta^2})/\delta^2\le1$, and the remainder is
$\log((1+\sqrt{1-\delta^2})/\delta)$. Thus
$H_7(s)\lesssim(1+\ell(s))^4 e^{-\ell(s)}$.

Choose a relatively compact open neighborhood $W$ of the identity
in $G$ with $W^{-1}W\cap\Gamma=\{1\}$. The $W\gamma$ for
$L(\gamma)<m+1$ are disjoint, have equal volume and lie in
$L<m+C_2$. With $x=t_1-t_2$, $y=t_2-t_3$ the above density
for $j=3$ is proportional to
$\sinh x\,\sinh y\,\sinh(x+y)\lesssim e^{2(x+y)}$, where
$L=x+y$. Consequently
\[
 \#\{\gamma\in\Gamma:L(\gamma)<m+1\}
 \lesssim\int_0^{m+C_2}t e^{2t}\,dt\lesssim(1+m)e^{2m}.
\]
In the first term of \eqref{eq:shell} the two lattice counts
contribute $e^{2m+2n}$ times a polynomial, whereas we may take
$B_{m,n}=C_3 M D_T(1+m+n)^4e^{-m-n}$. The exponentials cancel
after squaring. Summing over $O((1+T)^2)$ relevant shells gives
$S_T(\xi_T)\lesssim M^2D_T^2(1+T)^{12}$, proving
\eqref{eq:truncated} in dimension seven.

\Needspace{5\baselineskip}
\proofmark{A fixed spectral projection}{sec7-v}
\paragraph{A fixed spectral projection.}
Fix $0\ne f\in\mathbb C\Lambda$, write $b=f^*\ast f$ for
convolution, and put $q=\|\lambda_\Lambda(f)\|>0$.
Set $R_f=1+\max_{s\in\operatorname{supp}f}\ell(s)$ and
$k=\lfloor T/(6R_f)\rfloor$. The support of $b^{\ast k}$ lies in
$\ell(s)\le 2k(R_f-1)\le T/3$ by subadditivity. Also
\[
 \|b^{\ast k}\|_2
   =\|(\lambda_\Lambda(f)^*\lambda_\Lambda(f))^k\delta_e\|_2
   \le q^{2k}.
\]
For fixed $a>q$ let $P_a=1_{[a,\infty)}(|U(f)|)$. By the spectral
theorem and Cauchy--Schwarz,
\begin{align*}
 a^{2k}\|P_a\xi_T\|^2
 &\le\langle (U(f)^*U(f))^k\xi_T,\xi_T\rangle\\
 &=\sum_s b^{\ast k}(s)\langle U_s\xi_T,\xi_T\rangle
 \le S_T(\xi_T)^{1/2}q^{2k}.
\end{align*}
As $k/T\to 1/(6R_f)>0$, \eqref{eq:truncated} gives
\[
 \|P_a\xi\|\le\|\xi-\xi_T\|+
       S_T(\xi_T)^{1/4}(q/a)^k\longrightarrow0.
 \tag{V}\label{eq:fixed-projection}
\]
This uses the coefficients of $\xi_T$ throughout. The projection
$P_a$ is fixed and need not commute with $P(F_T)$. No rate for the
discarded mass is required. Since $P_a$ annihilates a total family,
it vanishes. Letting $a\downarrow q$ proves
$\|U(f)\|\le\|\lambda_\Lambda(f)\|$. Thus $U$ factors through
$C^*_r(\Lambda)$, equivalently $U\prec\lambda_\Lambda$.
\end{proof}

\Needspace{10\baselineskip}
\section{Proof of the criterion and return to the factor}\label{sec:end}
\begin{proof}[Proposed proof of Theorem~\ref{thm:geometry}]
We use the notation of the theorem. Covariance and equality of null
sets imply $s_*\mu\sim\mu$ for all $s\in\Lambda$. Statements about
invariance and equivariance are understood modulo null sets.
Countability lets us discard the translates of all exceptional
sets and work on invariant conull sets. Each invariant Borel set
$E$ gives a reducing projection $P(E)$. If $\mu(E)>0$, the normalized
restriction of $\mu$ has the same null sets as the spectral measure
on $P(E)\mathcal H$. We omit zero summands.

\paragraph{The part with a field of probabilities.}
Take a sequence of invariant sets admitting the field of
Lemma~\ref{lem:noflag} with measures approaching the supremum,
allowing the empty set. Their union $E_{\rm fl}$ admits such a field
by using the first set containing each point. The union attains the
supremum and thus contains every such set modulo null sets, by the
same pasting argument. Its spectral subrepresentation is weakly
contained in $\lambda_\Lambda$ by Lemma~\ref{lem:noflag}.

On $R_0=\mathcal R\setminus E_{\rm fl}$ no invariant subset of positive
measure admits an equivariant probability field on lines in $X$.
If $\mu(R_0)=0$ this proves the theorem. Otherwise let $\nu_0$ be
the normalized restriction to $R_0$ and $\beta$ the resulting law
of $b=(X,Y)$. Both conditional nonatomicity assumptions persist by
the \hyperref[par:transfer]{conditional density formula} in
Section~\ref{sec:flags}.

\paragraph{Three two-dimensional applications of Lemma~\ref{lem:scenery}.}
Both marginals are nonatomic by integration. Use the law of $Y$ over
a point, $X$ given $Y$, and $Y$ given $X$. Each joint law under
consideration is quasi-invariant by equivariant projection. The fiber
maps are projective diffeomorphisms. Countably many coordinate
restrictions cover each transformation, including restrictions
between different chart pieces.

A field of projective tangent probabilities on any positive invariant
set would pull back to its inverse image in $R_0$, still of positive
measure. For $X$ take the kernel of a representative of the tangent
direction. For $Y$ send its image line to $X$ by the isomorphism $p$
at the full triple. The equivariance checked in Section~\ref{sec:flags}
would give a forbidden field. Thus all three laws satisfy
\eqref{eq:flat}, also after fixed absolutely continuous reweightings.

\Needspace{5\baselineskip}
\proofmark{Separating atoms within each fiber}{sec8-split}
\paragraph{Separating atoms within each fiber.}
Disintegrate $\nu_0(db,dp)=\beta(db)\kappa_b(dp)$. Write
$s(b,p)=(sb,F_{s,b}p)$ and $R_s=d(s_*\nu_0)/d\nu_0$.
Comparing the two disintegrations of $s_*\nu_0$ gives, for
$\beta$-almost every $b$,
\[
  (F_{s,b})_*\kappa_b(dp')
   =\frac{R_s(sb,p')}{\int R_s(sb,q)\,d\kappa_{sb}(q)}
       \,\kappa_{sb}(dp')\ \sim\ \kappa_{sb}(dp').
 \tag{K}\label{eq:fiber-class}
\]
The denominator is the density of $s_*\beta$ relative to $\beta$
at $sb$, positive and finite almost everywhere. The comparison is
an identity of measures for almost every base point, so singleton
masses can be tested simultaneously. Put
\[
 R_{\rm at}=\{(b,p)\in R_0:\kappa_b(\{p\})>0\},\qquad
 R_{\rm na}=R_0\setminus R_{\rm at}.
\]
The singleton mass is measurable by taking limits of masses of
decreasing closed balls in fiber coordinates. By \eqref{eq:fiber-class}
and the bijectivity of the fiber maps, both sets are invariant.
They can both have positive conditional mass over the same $b$.

For $i\in\{\mathrm{at},\mathrm{na}\}$ put
$w_i(b)=\kappa_b((R_i)_b)$, using the section of $R_i$ over $b$.
If $\nu_0(R_i)>0$, the normalized restriction $\nu_i$ has base
and conditional laws
\[
  \beta_i=\frac{w_i}{\nu_0(R_i)}\,\beta,\qquad
  \kappa_b^i=\frac{1_{(R_i)_b}}{w_i(b)}\,\kappa_b
  \quad(\beta_i\text{-almost everywhere}).
  \tag{R}\label{eq:branch-law}
\]
In particular, $w_i$ need not be invariant. The first component has
purely atomic fiber laws and the second has nonatomic fiber laws.
As $\beta_i\ll\beta$, the endpoint conclusions hold on each part,
including after further fixed restrictions or reweightings.
The exclusion of fields on every positive invariant subset persists.

\paragraph{The nonatomic part.}
View $\nu_{\rm na}$ as a probability on the full smooth bundle
carried by $R_{\rm na}$. The sections of $R_{\rm na}$ need not be
manifolds. In smooth local frames the fiber is
$\mathrm{PGL}_2(\mathbb R)$ and the fiber map is $p\mapsto apc^{-1}$,
where $a,c$ depend on $s,b$. Identify the vertical tangent with
$\mathfrak{sl}(X)$ by $D=[\dot p\,p^{-1}]_0$, the traceless part.
A change of representative adds a scalar before taking this part.
Holding $b$ fixed gives
\[
  [a\dot p c^{-1}(apc^{-1})^{-1}]_0=aDa^{-1}.
\]
The local extensions and their derivatives are measurable on
countably many chart restrictions.

Each projective class of nonzero traceless $D$ gives a probability
on the lines in $X$. For $\det D<0$ take equal weights on the two
eigenlines. For $\det D=0$ take the point mass at $\ker D$.
For $\det D>0$ choose a nonzero alternating form $\omega$ on $X$.
The expression $\omega(v,Dv)$ has constant nonzero sign off the
origin because there are no real eigenlines. Hence
$q_D(v)=|\omega(v,Dv)|$ is a positive definite quadratic form.
Its conformal class is independent of the representatives and
$q_{aDa^{-1}}(av)$ is proportional to $q_D(v)$ by a positive constant.
Use the angular probability of this class on projective lines.
The three prescriptions are Borel and intertwine conjugation with
pushforward on lines. Integrating this kernel against a projective
tangent field on any positive invariant subset of $R_{\rm na}$
would give the excluded field. Lemma~\ref{lem:scenery} now yields
\eqref{eq:flat} for $\kappa_b^{\rm na}$ in dimension three.

\paragraph{The atomic part.}
For $\nu_{\rm at}$ we have quasi-invariance, both conditional
endpoint conclusions \eqref{eq:flat} with their reweighting property,
purely atomic conditional laws of $p$, and the exclusion of fields
on every positive invariant subset. Evaluation at a generator of $Y$
identifies $T_Y\mathbb P(\mathbb R^3)$ with $\mathbb R^3/Y$ up to
a scalar. Proposition~\ref{prop:jet-complements} therefore gives an
equivariant line complementary to $X$ and a plane complementary to
$Y$ on a common conull set. We make these choices before any local
cutoffs for testing vectors.

\Needspace{5\baselineskip}
\proofmark{The two mass bounds}{sec8-mass}
\paragraph{The two mass bounds.}
Fix a compact chart cutoff $K$ of positive $\nu_i$-mass and first
use the normalized restriction to $K$. For each initial segment of
the chosen coordinate order its joint law is absolutely continuous
with respect to its law before this fixed restriction. Thus the
reweighting conclusion of Lemma~\ref{lem:scenery} applies at every
stage. Work first in a relatively compact product chart.

On $R_{\rm at}$ apply Corollary~\ref{cor:product} to the endpoint
law in the order $Y,X$ with dimensions $2,2$. For the resulting
good endpoint set $H_T$ take $F_T=K\cap\pi_4^{-1}(H_T)$.
All atoms over one endpoint pair are counted in its endpoint law.
On $R_{\rm na}$ apply the same corollary in the order $Y,X,p$
with dimensions $2,2,3$. Use the smooth local coordinates of
Section~\ref{sec:flags}. The corollary takes all radii at the same
terminal time $T$ in each application.

A finite cover of $K$ by smaller chart pieces suffices. Fixed changes
of radius cost bounded covering numbers by local bi-Lipschitz
equivalence on the compact subcharts. Restoring the original mass
on each fixed piece and taking the union of the good sets gives
\[
 \nu_i(K\setminus F_T)\longrightarrow 0,\qquad
 \sup_v\nu_i\big(F_T\cap\pi_d^{-1}(\overline B(v,e^{-T}))\big)
       \le e^{-dT+o(T)}
\]
with $d=4$ on $R_{\rm at}$ and $d=7$ on $R_{\rm na}$.
The restrictions to $F_T$ are unnormalized.

\paragraph{The direct sum.}
The cutoffs serve only to test vectors. Lemma~\ref{lem:count} applies
to the two representations on $P(R_i)\mathcal H$ and gives weak
containment in $\lambda_\Lambda$ on each. Since
\[
 I_{\mathcal H}=P(E_{\rm fl})+P(R_{\rm at})+P(R_{\rm na})
\]
is an orthogonal sum of reducing projections, the norm of $U(f)$
for $f\in\mathbb C\Lambda$ is the maximum of the corresponding norms
on the nonzero summands. Thus $U\prec\lambda_\Lambda$.
\end{proof}

\Needspace{14\baselineskip}
\proofmark{Application to the original factor}{sec8-application}
\paragraph{Application to the original factor.}
Return to the Walsh vector $\xi$ from Lemma~\ref{lem:walsh}.
On $\mathcal H_W$ the spectral measure is normalized and the probability
$\mu$ of Section~\ref{sec:flags} has exactly its null sets.
Corollary~\ref{lem:endpoint-conditionals} and the
\hyperref[par:transfer]{change of endpoint law} give both conditional
nonatomicity hypotheses. Theorem~\ref{thm:geometry}, subject to the
proposed proof above, therefore gives
$D|_{\mathcal H_W}\prec\lambda_\Lambda$.

Let $\Pi$ be the orthogonal projection onto $\mathcal H_W$ and
$e=P(W)$. All the generators of $\mathcal H_W$ belong to $e\mathcal D$,
and taking $E=W$ and the identity group element among the generators
gives $\zeta\in\mathcal H_W$. Hence
\[
 \Pi\le e,\qquad e\xi=\zeta/\sqrt2\in\mathcal H_W,\qquad
 \Pi\xi=\Pi e\xi+\Pi(1-e)\xi=e\xi .
\]
In particular $\|\Pi\xi\|^2=\alpha(W)=1/2$. We apply
Lemma~\ref{lem:obstruction} to \emph{the original vector} $\eta_0=\xi$,
whose orbit maps agree on $Q$ and whose marginals are $\tau$.
The lemma gives $\Pi\xi=0$, a contradiction. In this application
\eqref{eq:projected-centrality} gives marginal bounds $2\tau$ for the
normalized projection $\zeta$. Neither equality of $\Pi$ with $e$ nor
traciality after projection is needed.

This rules out the algebra $A$ produced by the central cut and diagonal
amplification in Section~\ref{sec:start}. The proposed conclusion is
therefore
\[
  D_0\subset L\Gamma\ \text{diffuse and unital}
  \quad\Longrightarrow\quad D_0'\cap L\Gamma\ \text{amenable}.
\]

\paragraph{The two uses of the obstruction.}
The first application of Lemma~\ref{lem:obstruction}, on
$P(W_{11})\mathcal D$, uses only the flag action. It fixes the wall
mass before the orbit count \eqref{eq:atom-count}. The second uses
Theorem~\ref{thm:geometry} on $\mathcal H_W$. In that theorem the
branch laws \eqref{eq:branch-law} are fixed before the sets $F_T$
are chosen, and \eqref{eq:fixed-projection} tests a fixed projection
against varying vectors. Neither application depends on
Appendix~\ref{app:strong}.

\paragraph{Relation to the property (T) question.}
Assuming this conclusion, let $B\subset pMp$ be any nonamenable
$\mathrm{II}_1$ subfactor with unit $p$. If $R=B'\cap pMp$ were
not atomic, the complement in $p$ of the sum of a maximal orthogonal
family of minimal projections of $R$ would give a nonzero $q\in R$
with $qRq$ diffuse. Adjoin to $qRq$ a diffuse abelian algebra with
unit $1-q$ if $q\ne1$. Applying solidity in $M$ and cutting back by
$q$ shows that $(qRq)'\cap qMq$ is amenable. The normal homomorphism
$b\mapsto bq$ is injective by factoriality of $B$. Its image lies in
this relative commutant and admits a trace-preserving expectation,
contradicting nonamenability. Thus $R$ is atomic. No finite-dimensional
bound on $R$ follows from this argument.

In particular the conclusion applies to property (T) $\mathrm{II}_1$
factors. If such a factor were amenable, trace-preserving expectations
onto finite-dimensional subalgebras could approximate the identity
pointwise in $L^2$ [\paperref{AP}, Theorem~11.1.3]. Property (T) would force
uniform approximation on the unit ball [\paperref{AP}, Definition~14.2.1].
For any fixed finite-dimensional range the projections of an infinite
orthonormal sequence of unitaries, for example the powers of a Haar
unitary, tend to zero in $L^2$. This precludes uniform approximation.
The reduction uses no assumption that every nonamenable algebra contains
a property (T) subfactor.

\clearpage
\appendix
\section{Endpoint projections and the trace formula}\label{app:strong}

We retain the Walsh family and the notation of
Sections~\ref{sec:pvm}--\ref{sec:atoms}. Here we prove that
$T=2T_\circ$ and $S=2S_\circ$ are projection-valued and identify
the joint law of the two endpoints. The argument through
Section~\ref{sec:end} uses only the positive operator-valued measures
of Section~\ref{sec:pvm} and the direct count of Section~\ref{sec:atoms}.
In particular, none of the results below enters the proof of
Theorem~\ref{thm:geometry} or its main application.

\subsection*{Separated products on the wall}

For $g\in\Gamma$ let $\sigma_1(g)\ge\sigma_2(g)\ge\sigma_3(g)$ be the
singular values. Put
\[
 \mathcal D_t=\left\{g\in\Gamma:
  \min\left(\frac{\sigma_1(g)}{\sigma_2(g)},\frac{\sigma_2(g)}{\sigma_3(g)}\right)>t\right\}.
\]
We will use the uniform estimate
\[
 \varepsilon_t=\sup_{u\in\mathcal U(A)}\|1_{\mathcal D_t}\widehat u\|_2
 \longrightarrow0. \tag{W}\label{eq:wall}
\]
If this fails, choose $u_n\in\mathcal U(A)$ with squared Fourier mass
at least $\delta>0$ on $\mathcal D_n$. In the Hilbert ultrapower of $H$
the vector $(\widehat{u_n})_\omega$ is $Q$-central with tracial marginals.
Use the covariant spectral measure obtained from the continuous functions
on $\mathcal Z$ as in Section~\ref{sec:pvm}. For $t>1$ let $C_t$ be the
closed set on which the ratio of the second singular value to the first
is at most $1/t$ for both projective matrices. On group points the two
ratios are $\sigma_2/\sigma_1$ and $\sigma_3/\sigma_2$, so
$\mathcal D_n\subset C_t$ for $n>t$. Every continuous majorant of
$1_{C_t}$ integrates to at least $\delta$ in the limit. By regularity
$C_t$ has spectral mass at least $\delta$. Intersecting over integer
$t>1$ gives the same lower bound on $W_{11}$.
\hyperref[par:flagabs]{Flag absorption} from Section~\ref{sec:pvm} and Lemma~\ref{lem:obstruction}
give a contradiction.

\Needspace{7\baselineskip}
\proofmark{Lemma A.1. Bounded multiplicity}{mark:lem:wall-multiplicity}
\begin{lemma}[Bounded multiplicity]\label{lem:wall-multiplicity}
Suppose $E,F\subset W$ are compact and $Y(E)\cap Y(F)=\varnothing$.
There are open neighborhoods $\mathcal O_E,\mathcal O_F$ of $E,F$
in $\mathcal Z$ and a constant $C$ such that $(g,h)\mapsto gh^{-1}$
on $(\mathcal O_E\cap\Gamma)\times(\mathcal O_F\cap\Gamma)$ has
multiplicity at most $C$. With these neighborhoods and $C$ fixed,
for each $t>1$ there is a finite set $K_t\subset\Gamma$ such that
$gh^{-1}\in\mathcal D_t$ whenever both $g,h$ avoid $K_t$.
For disjoint image sets $X(E),X(F)$ the same conclusions hold
with $g^{-1}h$ in place of $gh^{-1}$.
\end{lemma}

\begin{proof}
We first show that the possible right translations $r$ with
$g,gr\in\mathcal O_E$ and $h,hr\in\mathcal O_F$ form a finite set for suitable neighborhoods.
Otherwise, shrinking neighborhoods and passing to subsequences, we find
$r_i\to\infty$ and operator-norm normalized limits
$G,H_0,G',H',D$ of $g_i,h_i,g_i r_i,h_i r_i,r_i$, respectively.
The first four limits represent the first coordinates of points of
$E,F,E,F$. The last limit has norm one and determinant zero.
Passing to limits of the ratios
$\|g_i r_i\|/(\|g_i\|\|r_i\|)$ and $\|h_i r_i\|/(\|h_i\|\|r_i\|)$ gives
\[
 GD=cG',\qquad H_0D=dH',\qquad c,d\in[0,1].
\]
If $D$ has rank one then $c=d=0$, so its image is contained in
two distinct kernel lines. If $D$ has rank two neither product vanishes,
so both have rank two and $\ker G'=\ker D=\ker H'$.
Both cases are impossible. Each other decomposition of a fixed $gh^{-1}$
has the form $(gr)(hr)^{-1}$ for a unique such $r$.

The rank-two condition on the first coordinate is relatively open
in the boundary and the kernel is continuous there. By compactness
we may shrink the neighborhoods so their closures meet the boundary
only in $W$ and the resulting two compact kernel sets remain disjoint.
For divergent sequences in these neighborhoods, take normalized
subsequential limits of both matrices and their inverses.
The inverse limit for $h$ has image $\ker H_0$,
so multiplying it on the left by $G$ gives a nonzero rank-one matrix.
The same holds with $g,h$ reversed. Thus the normalized product and
its normalized inverse both tend along the subsequence to rank-one
matrices. Failure of the claim for a fixed $t$ would give a sequence of
counterexamples with both inputs escaping all finite sets, contrary
to these two limits. For the image version use
$\ker G^{\mathsf T}=(\operatorname{im}G)^\perp$ and
$g^{\mathsf T}(h^{\mathsf T})^{-1}=(h^{-1}g)^{\mathsf T}$.
Transposition acts on both coordinates of $\mathcal Z$, and transpose
and inversion preserve $\mathcal D_t$ and multiplicities.
\end{proof}

\Needspace{9\baselineskip}
\subsection*{The two endpoint projections}

Write $E_Q$ for the trace-preserving expectation onto $Q$ and
$e_Q$ for the projection from $H$ onto $L^2(Q)$. On the basic
construction $N=R(Q)'=\langle M,e_Q\rangle$ use the canonical semifinite
trace $\mathrm{Tr}(xe_Q y)=\tau(xy)$ for $x,y\in M$
[\paperref{AP}, Section~9.4, (9.3)]. We identify $M$ with its left action on $H$.

\Needspace{7\baselineskip}
\proofmark{Lemma A.2. Projection and compression}{mark:lem:wall-endpoints}
\begin{lemma}[Endpoint projections and mixed compression]\label{lem:wall-endpoints}
The vector $\zeta=\sqrt2\,e\xi$ is $Q$-central with tracial marginals.
The maps $U_+=\sqrt2\,eU$ and $V_+=\sqrt2\,eV$ are isometries and
\[
 U_+^*V_+=e_Q .\tag{E}\label{eq:overlap}
\]
The covariant measures
\[
 T(B)=U_+^*P_X(B)U_+=2T_\circ(B),\qquad
 S(C)=JV_+^*P_Y(C)V_+J=2S_\circ(C)
\]
are projection-valued probability measures in $N$ for the left action.
Their scalar laws at $\widehat1$ are $\nu_X,\nu_Y$. The positive
operator-valued probability measures $b,c$ in $Q$ determined by
\[
 e_QT(B)e_Q=b_B e_Q,\qquad e_QS(C)e_Q=c_C e_Q
\]
satisfy $\nu(X\in B,Y\in C)=\tau(b_B c_C)$.
\end{lemma}
\begin{proof}
\textbf{Normalization on the center.}
For an invariant Borel set $F\subset\mathcal Z$ put $E=P(F)$.
The two left and right group actions commute with $E$.
By intertwining, $U^*EU$ commutes with $L(M)$ and $V^*EV$ with $R(M)$.
The matrix coefficient argument in Section~\ref{sec:pvm} also gives
commutation with $R(Q)$ and $L(Q)$, respectively. Therefore
\[
 U^*EU=R(z_F),\qquad V^*EV=L(t_F),\qquad
 0\le z_F,t_F\le1,\qquad z_F,t_F\in Q'\cap M=Z(Q).
\]
Indeed $A\subset Q$ implies $Q'\cap M\subset A'\cap M=Q$.
For every projection $p\in Z(Q)$ both $\tau(pz_F)$ and $\tau(pt_F)$
equal $\|E\eta_p\|^2$, where $\eta_p=U\widehat p=V\widehat p$.
Thus $z_F=t_F$.

For $F=W$, the projection $P(W)+P(W^-)$ fixes $\xi$, so by
invariance it fixes the left and right group orbits of $\xi$
and hence $U(H)$ and $V(H)$. Each $\eta_p$ is fixed by the
componentwise conjugation $\mathcal J$, since $p$ and each Walsh
character are commuting self-adjoint elements. Inversion exchanges
the walls, so
\[
 \tau(pt_W)=\|e\eta_p\|^2=\|P(W^-)\eta_p\|^2=\tfrac12\tau(p).
\]
Testing all central projections gives $t_W=I/2$.
Consequently $U_+,V_+$ are isometries agreeing on $L^2(Q)$.
On group polynomials they give the left and right orbit maps at
$\zeta$. Their $L^2$ extensions therefore give $Q$-centrality
and tracial marginals. Section~\ref{sec:pvm} now gives covariance,
membership in $N$, total mass $I$ and the asserted scalar laws for $T,S$.

\medskip\noindent{\textbf{Mixed compression.}}
For an arbitrary invariant $F$, take $E=P(F)$ and put $D_F=V^*EU$.
For $q\in Q$, $x\in M$ and group polynomials $q_i\to q$ in $L^2$,
\[
 \pi(L(q_i))U\widehat x\longrightarrow U\widehat{qx},
 \qquad
 \pi(L(q_i))V\widehat x\longrightarrow V\widehat{qx}.
\]
The first follows from $\|(q_i-q)x\|_2\le\|x\|_\infty\|q_i-q\|_2$.
The second follows from $V\widehat x=\pi(R(x))\xi$ and
$U\widehat q=V\widehat q$. Applying the latter limit also to $q_i^*$
and moving the group polynomials across $E$ inside matrix coefficients
gives $D_F L(q)=L(q)D_F$. This does not require $\pi$ to be normal.

For each Walsh character $w$ the self-adjoint permutation $W_w$
commutes with $E$ and satisfies
\[
 W_w U=U R(w),\qquad W_w V=V L(w).
\]
Indeed at label $u$ the two products are $xwu$ and $uwx$.
It follows that $D_F R(w)=L(w)D_F$, hence
$D_F L(w)R(w)=D_F$. The operators
$N_n^{-1}\sum_{w\in F_n}L(w)R(w)$ are orthogonal projections onto
decreasing fixed spaces, with strong limit $e_Q$. To see the last
assertion, apply the averages to $x\in M$. Each is bounded in
operator norm by $\|x\|_\infty$, so the $L^2$ limit belongs to $M$
and commutes with every $w$. The characters generate $A$, hence the
limit belongs to $Q$. The averages fix $L^2(Q)$ pointwise, and $M$
is dense in $H$. We obtain
\[
  D_F=D_F e_Q=V^*EVe_Q=L(t_F)e_Q,\qquad
  \langle E U\widehat x,V\widehat{y^*}\rangle
       =\tau(y\,t_F E_Q(x))\quad (x,y\in M).
\]
Here $Ue_Q=Ve_Q$. Taking $F=W$, multiplying by two and taking adjoints
gives \eqref{eq:overlap}. This calculation precedes the proof that
$T$ and $S$ are projection-valued.

\medskip\noindent{\textbf{An estimate before taking limits.}}
Let $M_f$ be multiplication by $f$ in the Fourier basis of $H$. For
$0\le f\le1$ put
\[
 A_n(f)=\frac1{N_n}\sum_{u\in F_n}R(u)^*M_f R(u),\qquad
 B_n(f)=\frac1{N_n}\sum_{u\in F_n}L(u)^*M_f L(u).
\]
Take compact $E,F\subset W$ with separated endpoints as below and
continuous $0\le f,k\le1$ supported in the respective neighborhoods of
Lemma~\ref{lem:wall-multiplicity}. These functions act through their
restrictions to $\Gamma$.
Use $L_n=A_n$ for disjoint image sets and $L_n=B_n$ for disjoint kernel
sets. With multiplicity bound $C$ independent of $t$ and finite exceptional
input set $K_t$, we claim that for each $t>1$ and all $n,m$
\[
 \|L_n(f)L_m(k)\|
 \le \sqrt C\,\varepsilon_t+|K_t|(2^{-n}+2^{-m}).
 \tag{P}\label{eq:finiteproduct}
\]
Delete $K_t$ from the multipliers on the group. For either average at
level $n$, the difference between the original and truncated operators
is positive of norm at most $|K_t|/N_n$. Indeed Bessel's inequality
applied to $x^*\lambda_g$ and $\lambda_g x^*$ gives, respectively,
\[
 \sum_{u\in F_n}|\widehat{xu}(g)|^2\le\|x\|_2^2,\qquad
 \sum_{u\in F_n}|\widehat{ux}(g)|^2\le\|x\|_2^2 .
\]
Sum these bounds over $K_t$ in the quadratic forms. Both original
and truncated operators are contractions, giving the two error terms.

Write $f,k$ temporarily for the truncated multipliers. We estimate
$\langle L_n(f)\widehat x,L_m(k)\widehat y\rangle$ for $x,y\in M$,
identifying Fourier vectors with their elements in $L^2(M)$.
In the image case put $\eta_u=f\widehat{xu}$ and $\theta_v=k\widehat{yv}$.
The pairing at labels $u,v$ is
\[
 \langle \eta_u u^*,\theta_v v^*\rangle
    =\tau\big((v^*u)^*\theta_v^*\eta_u\big).
\]
The output $h^{-1}g$ is the inverse of $g^{-1}h$ in
Lemma~\ref{lem:wall-multiplicity}. In the kernel case set
$\eta_u=f\widehat{ux}$ and $\theta_v=k\widehat{vy}$, giving
\[
 \langle u^*\eta_u,v^*\theta_v\rangle
   =\tau\big((uv^*)^*\eta_u\theta_v^*\big)
\]
with output $gh^{-1}$. The products $\theta_v^*\eta_u$ in the first case
and $\eta_u\theta_v^*$ in the second are
supported in $\mathcal D_t$ and their $L^2$ norms are at most
$\sqrt C\,\|x\|_2\|y\|_2$. To see this for the image case, write $a_g,b_h$
for the respective coefficients. Cauchy--Schwarz gives
\[
 \sum_s\left|\sum_{h^{-1}g=s}\overline{b_h}a_g\right|^2
 \le C\sum_{g,h}|a_g|^2|b_h|^2 .
\]
The same proof works for $gh^{-1}$. Start with finite Fourier sums,
then use this bilinear estimate and $L^2\cdot L^2\subset L^1$ to identify
the limit with the indicated product. Since $v^*u,uv^*\in\mathcal U(A)$,
\eqref{eq:wall} bounds the two pairings by
$\sqrt C\,\varepsilon_t\|x\|_2\|y\|_2$ in absolute value. Average over
$F_n\times F_m$, use self-adjointness and take the supremum over
unit vectors by density. Restoring the two error terms proves
\eqref{eq:finiteproduct}.

\medskip\noindent{\textbf{Projection property.}}
For the original continuous functions the weak operator ultralimits
of $A_n(f),B_n(f)$ are $U^*P(f)U,V^*P(f)V$ with $P(f)=\int f\,dP$.
This follows directly by testing on $\widehat x,\widehat y$ in the
definition of $U,V$. Write $L_\infty(f)$ for the limit of the
chosen average $L_n(f)$. At fixed $t$, separate weak operator continuity
of multiplication and lower semicontinuity of the norm give in order
\[
 \|L_\infty(f)L_m(k)\|\le\sqrt C\,\varepsilon_t+|K_t|2^{-m},
 \qquad \|L_\infty(f)L_\infty(k)\|\le\sqrt C\,\varepsilon_t.
\]
First $n$ varies with $m$ fixed, then $m$ varies. No simultaneous
weak limit of products is used. Only now let $t\to\infty$, keeping
$C$ and the neighborhoods fixed. By \eqref{eq:wall} the product vanishes.

Now decrease the continuous cutoffs to $1_E,1_F$ within the fixed
neighborhoods. Bounded strong convergence gives
\[
 (U^*P(E)U)(U^*P(F)U)=0\quad\text{if }X(E)\cap X(F)=\varnothing ,
\]
and the corresponding identity with $V,Y$.

For disjoint Borel sets $B_1,B_2$ of planes put
$E_i=\{z\in W:X(z)\in B_i\}$. Given $a,b\in H$, take compact
$K_1\subset E_1,K_2\subset E_2$ with arbitrarily small respective
errors $\|P(E_1\setminus K_1)Ua\|$ and $\|P(E_2\setminus K_2)Ub\|$.
This uses inner regularity for two finite scalar measures, separately.
Then $U^*P(K_1)Ua$ and $U^*P(K_2)Ub$ are orthogonal by the preceding
product identity. Passing to the limit and multiplying the vectors by
two gives $\langle T(B_1)a,T(B_2)b\rangle=0$. The same argument with
$V$ and conjugation by $J$ gives orthogonality for $S$. Using a set and its
complement proves $T(B)^2=T(B)$ and $S(C)^2=S(C)$. Write
$S_0(C)=JS(C)J$. Comparing squared norms yields
\[
 P_X(B)U_+=U_+T(B),\qquad P_Y(C)V_+=V_+S_0(C).
\]
For example the squared norm of the first difference on $a$ is
$\langle(T(B)-T(B)^2)a,a\rangle$.

\medskip\noindent{\textbf{Joint law.}}
On $L^2(Q)$ the commutant of the right $Q$-action is the left $Q$-action,
and $e_Q\in N$. Thus $e_QNe_Q=Qe_Q$. Compression and the inverse of
the normal isomorphism $q\mapsto qe_Q$ give the positive operator-valued
probability measures $b,c$. Since $Je_Q=e_QJ$ and
$c_C$ is positive, $e_QS_0(C)\widehat1=\widehat{c_C}$. The two
ambient spectral projections commute. Thus \eqref{eq:overlap} gives
\[
 \begin{aligned}
 \nu(X\in B,Y\in C)
 &=\langle P_X(B)\zeta,P_Y(C)\zeta\rangle\\
 &=\langle U_+T(B)\widehat1,V_+S_0(C)\widehat1\rangle\\
 &=\langle e_QT(B)\widehat1,e_QS_0(C)\widehat1\rangle\\
 &=\langle\widehat{b_B},\widehat{c_C}\rangle
   =\tau(c_C b_B)=\tau(b_B c_C).
 \end{aligned}
\]
Positivity also follows from $\tau(b_B c_C)=\tau(c_C^{1/2} b_B c_C^{1/2})$.
We use neither commutation of $T,S$ on $H$ nor idempotence of $b_B,c_C$.
\end{proof}

\subsection*{The cyclic bimodule}

\Needspace{7\baselineskip}
\proofmark{Corollary A.3. The basic construction}{mark:cor:basic}
\begin{corollary}[The basic construction]\label{cor:basic}
Let $\mathcal K=\overline{\operatorname{span}}\{D(g,h)\zeta:g,h\in\Gamma\}$.
It carries the normal left and right actions extending the group actions,
and $\mathcal K=\overline{\operatorname{span}}\,M\zeta M$ for these actions.
There is a unitary bimodule identification
\[
 L^2(N,\mathrm{Tr})\longrightarrow\mathcal K,\qquad
 x e_Q y\longmapsto x\zeta y .
\]
The restrictions of $P_X(B),P_Y(C)$ to $\mathcal K$ correspond to
multiplication on the left by $T(B)$ and on the right by $S(C)$.
\end{corollary}
\begin{proof}
For group polynomials $x,y,z,t$, use the group actions to interpret
products with $\zeta$. By \eqref{eq:overlap},
\[
 \langle x\zeta y,z\zeta t\rangle
  =\langle U_+\widehat{z^*x},V_+\widehat{ty^*}\rangle
  =\tau(yt^*E_Q(z^*x))
  =\mathrm{Tr}((z e_Q t)^*x e_Q y).
\]
Group polynomials on the two sides give the same closed span in
$L^2(N,\mathrm{Tr})$ as arbitrary $x,y\in M$, by approximating one
side at a time and using $\|xe_Q\|_{2,\mathrm{Tr}}=\|e_Qx\|_{2,\mathrm{Tr}}=\|x\|_2$.
For $a\in N$, take a uniformly bounded net of polynomials $a_i$ in
$M,e_Q$ converging strongly to $a$ by Kaplansky density. Then $a_i e_Q\in M e_Q$ by $e_Q x e_Q=E_Q(x)e_Q$.
Also $\|(a_i-a)e_Q\|_{2,\mathrm{Tr}}\to0$, since
$d\mapsto\mathrm{Tr}(e_Q d e_Q)$ is a finite normal functional.
Taking adjoints gives the right-hand version. For $a,b\in N$,
approximate $ae_Q b$ first by $xe_Q b$ with $x\in M$ and then,
with $x$ fixed, by $xe_Q y$ with $y\in M$. Thus the closed linear
span of $M e_Q M$ contains $N e_Q N$. If $v$ is orthogonal to the latter, then $v b e_Q$
is orthogonal to $N e_Q$ for all $b\in N$, by the trace identity.
It is zero since $N e_Q$ is dense in $L^2(N,\mathrm{Tr})e_Q$.
The central support of $e_Q$ is one because $M e_Q H$ is dense.
Hence $v$ is annihilated on the right by a weakly dense ideal
and $v=0$ by normality of the right action. The resulting unitary onto $\mathcal K$ transports the
normal bimodule actions and gives the stated formula for all $x,y\in M$.

The isometry $\widehat x\mapsto xe_Q$ intertwines $N$ on $H$ with
left multiplication, as is checked on $M$ and $e_Q$. Writing $I_\ell\widehat x=xe_Q$ and
$I_r\widehat y=e_Qy=(I_\ell J\widehat y)^*$, we obtain
\[
  I_r(JS(C)J\widehat y)
  =(S(C)I_\ell J\widehat y)^*
  =(I_r\widehat y)S(C).
\]
Under the unitary these two maps become $U_+$ and $V_+$, respectively.
Use the endpoint intertwining identities in Lemma~\ref{lem:wall-endpoints}
and commute each endpoint projection with the opposite group action.
This proves the assertions on the dense group span and hence throughout.
\end{proof}

Taking $E=W$ in the definition of $\mathcal H_W$ in Section~\ref{sec:flags}
shows $\mathcal K\subset\mathcal H_W$.
The two endpoint projection families preserve $\mathcal K$. We make
no such assertion for $P(E)$ with an arbitrary Borel $E\subset W$.
Indeed the separation in Lemma~\ref{lem:wall-multiplicity} concerns
the endpoints. It need not hold for disjoint sets of matrices.
This explains why $\mathcal H_W$ was defined using all spectral multipliers.

\subsection*{A quantitative estimate for finite partitions}

The endpoint projections give a second proof of nonatomicity and
a bound on the probability of predicting an endpoint cell from the other endpoint in Corollary~\ref{cor:prediction}.

\Needspace{7\baselineskip}
\proofmark{Lemma A.4. Finite partitions}{mark:lem:endpoint-finite-trace}
\begin{lemma}[A direct estimate on partitions]\label{lem:endpoint-finite-trace}
Let $T$ be a covariant projection-valued probability measure in $R(Q)'$
on a standard Borel $\Gamma$-space with scalar law $\sigma$ at $\widehat1$.
Suppose $\sigma$ is nonatomic and $\sigma(\operatorname{Fix}(g))=0$
for $g\ne 1$. Let $\mathcal B_n$ be refining finite Borel partitions
separating points. For a fixed cell $E\in\mathcal B_m$ and $n\ge m$ put
\[
        D_{n,E}=\sum_{B\in\mathcal B_n,\ B\subset E}T(B)e_Q T(B).
\]
For every $\eta\in L^2(M)$ one has
\[
   \limsup_{n\to\infty}\langle D_{n,E}\eta,\eta\rangle
       \le \sigma(E)\|\eta\|_2^2.
\]
In particular, with $b_B e_Q=e_Q T(B)e_Q$,
\[
  \limsup_{n\to\infty}\sum_{B\in\mathcal B_n}\|b_B\|_2^2
       \le\sum_{E\in\mathcal B_m}\sigma(E)^2
       \qquad\text{for every }m .
\]
\end{lemma}

\begin{proof}
Put $\theta_B=T(B)\widehat1$. For a group polynomial $x$ and $q\in Q$,
commutation with the right $Q$-action gives
\[
 |\langle T(B)\widehat x,\widehat q\rangle|
   =|\langle\widehat x,\theta_B q\rangle|
   \le \|x^*\theta_B\|_2\,\|q\|_2 .
\]
Taking the supremum over the unit ball for $\|\cdot\|_2$ in $Q$, we get
\begin{align*}
 \langle D_{n,E}\widehat x,\widehat x\rangle
   &=\sum_{B\subset E}\|e_Q T(B)\widehat x\|_2^2\\
   &\le \sum_{B\subset E}\langle xx^*\theta_B,\theta_B\rangle .
\end{align*}
The identity coefficient of $xx^*$ contributes $\|x\|_2^2\sigma(E)$.
For a fixed $g\ne1$, use $T(B)\lambda_g T(B)=\lambda_g T(B\cap g^{-1}B)$.
Cauchy--Schwarz gives
\[
 \sum_{B\subset E}|\langle\lambda_g\theta_B,\theta_B\rangle|
 \le \sum_{B\subset E}\sqrt{\sigma(B\cap g^{-1}B)\sigma(B)}
 \le \sqrt{\sigma(E)\,\sigma\{u:B_n(u)=B_n(gu)\}},
\]
where $B_n(u)$ denotes the cell containing $u$.
The sets in braces decrease to $\operatorname{Fix}(g)$ and their masses
tend to zero. There are only finitely many coefficients in $xx^*$.
This proves the first assertion on group polynomials. Since
$0\le D_{n,E}\le T(E)\le1$, the assertion extends by density to all vectors.

Now take $\eta=T(E)\widehat1$. Its squared norm is $\sigma(E)$, while
$T(B)\eta=\theta_B$ for $B\subset E$ and $e_Q\theta_B=\widehat{b_B}$.
Summing over the fixed finite partition $\mathcal B_m$ proves the second
estimate. Its right side tends to zero as $m\to\infty$, since it is the
mass under $\sigma\otimes\sigma$ of a decreasing sequence of sets
with intersection the diagonal. Only the scalar fixed-point and
nonatomicity hypotheses on $\sigma$ have been used in this lemma.
\end{proof}

\Needspace{7\baselineskip}
\proofmark{Corollary A.5. Prediction of a cell}{mark:cor:prediction}
\begin{corollary}[Prediction of a cell]\label{cor:prediction}
For refining finite Borel partitions $\mathcal B_n$
of $\mathcal X$ with mesh tending to zero and the cell $B_n(X)$
containing $X$, one has
\[
 \sup_{\phi:\mathcal Y\to\mathcal B_n}
      \nu\{B_n(X)=\phi(Y)\}
 \ \le\ \left(\sum_{B\in\mathcal B_n}\|b_B\|_2^2\right)^{1/2}
 \ \longrightarrow 0 ,
\]
where the supremum is over Borel maps. The reverse estimate holds with $c_C$ in place of $b_B$.
\end{corollary}

\begin{proof}
The marginal laws are nonatomic and essentially free by Lemmas~\ref{lem:wall-endpoints}
and~\ref{lem:endpoint-subspaces}. Apply Lemma~\ref{lem:endpoint-finite-trace}
to the image measure $T$ with $\sigma=\nu_X$. To relate this estimate
to the basic construction, let $\Pi_n(\eta)=\sum_{B\in\mathcal B_n}T(B)\eta T(B)$
on $L^2(N,\mathrm{Tr})$. Each $\Pi_n$ is an orthogonal projection, so
\[
 \|\Pi_n(e_Q)\|_{2,\mathrm{Tr}}^2
 =\sum_{B\in\mathcal B_n}\mathrm{Tr}(e_Q T(B)e_Q T(B))
 =\sum_{B\in\mathcal B_n}\|b_B\|_2^2\longrightarrow0.
\]
In fact we can bound the conditional probabilities in $L^2$.
Write $\nu_y$ for the law of $X$ given $Y=y$ and $\nu_Y$ for the law of $Y$.
For each cell $C$ of positive $\nu_Y$-mass in a finite partition of $\mathcal Y$,
Lemma~\ref{lem:wall-endpoints} and Cauchy--Schwarz for the positive functional
$d\mapsto\tau(c_C d)$ give
\[
 \frac{\nu(X\in B,Y\in C)^2}{\nu_Y(C)}
   =\frac{\tau(c_C b_B)^2}{\tau(c_C)}
   \le\tau(c_C b_B^2).
\]
Cells with $\nu_Y(C)=\tau(c_C)=0$ have $c_C=0$ by faithfulness.
Sum over the remaining cells, using $\sum_C c_C=1$.
The sum on the left is the squared $L^2$ norm of
the conditional expectation of $y\mapsto\nu_y(B)$ on the partition.
Taking refining partitions generating the Borel sets, the $L^2$ convergence
of these expectations gives $\int\nu_y(B)^2\,d\nu_Y(y)\le\tau(b_B^2)$.
Consequently
\[
 \int\sum_{B\in\mathcal B_n}\nu_y(B)^2\,d\nu_Y(y)
       \le\|\Pi_n(e_Q)\|_{2,\mathrm{Tr}}^2\longrightarrow0.
\]
For fixed $y$ the sum is the probability that two independent samples
from $\nu_y$ are in the same cell. These events decrease to the diagonal,
whose mass is the sum of the squares of the atomic weights. Thus
$\nu_y$ is nonatomic almost surely. Also the success probability of
any $\phi$ is at most $\int\max_B\nu_y(B)\,d\nu_Y(y)$, bounded by the
square root of the last display's left side. In particular every
Borel graph $X=b(Y)$ is null. Interchanging the two coordinates and using the symmetric trace formula of Lemma~\ref{lem:wall-endpoints} with $S$ proves the same result for $Y$ given $X$.
\end{proof}

\subsection*{The scalar criterion and the alternative final step}

For completeness we keep the scalar criterion from Revision~7.
It supplies a second route from the geometric criterion to amenability.
The argument in Section~\ref{sec:end} closes directly with
Lemma~\ref{lem:obstruction}.

\Needspace{7\baselineskip}
\proofmark{Proposition A.6. A scalar criterion}{mark:prop:scalar}
\begin{proposition}[A scalar test for amenability]\label{prop:scalar}
For any unital von Neumann subalgebra $Q\subset M$, write $E_Q$ for
the trace-preserving expectation and $e_Q$ for the orthogonal projection
onto $L^2(Q)$. Then $Q$ is amenable if and only if for every finitely
supported family of complex numbers $f(g,h)$,
\[
 \left|\sum_{g,h} f(g,h)\langle e_Q\delta_g,\delta_h\rangle\right|
       \le \left\|\sum_{g,h} f(g,h)\lambda_{\Lambda}(g,h)\right\|.
       \tag{A}\label{eq:scalar}
\]
\end{proposition}
\begin{proof}
The coefficient is $\tau(E_Q(\lambda_g)\lambda_h^*)$. Identify
$C^*_r(\Lambda)$ with $C^*_r\Gamma\otimes_{\min}(C^*_r\Gamma)^{\rm op}$
using $\lambda_g\otimes(\lambda_h^*)^{\rm op}$. The inequality makes
the functional on the left before taking absolute values unital of
norm one on the reduced completion, hence a state. Both marginals
are $\tau$. The extension argument in the proof of
Lemma~\ref{lem:obstruction} uses only exactness and marginal domination
at this stage. It gives a state on $M\otimes_{\min}M^{\rm op}$ normal
on each leg. On group polynomials its value at $x\otimes y^{\rm op}$
is $\tau(E_Q(x)y)$. Both expressions are separately normal, so taking
ultraweak limits in one variable at a time proves equality for all
$x,y\in M$. Restricting to $Q\otimes_{\min}Q^{\rm op}$ gives the state
$x\otimes y^{\rm op}\mapsto\tau(xy)$ there. Since $\tau|_Q$ is faithful,
the conditional expectation argument of Lemma~\ref{lem:obstruction}
applies with support one and proves amenability of $Q$.

For the converse use finite-dimensional approximation inside $Q$
by Connes' theorem [\paperref{AP}, Theorem 11.1.3]. For each finite-dimensional
unital $D\subset Q$ the functional
\[
       x\otimes y^{\rm op}\longmapsto
            \tau(E_D(x)E_D(y))
\]
is a state for the minimal tensor norm. Indeed compose the spatial
tensor product of $E_D$ and $E_D^{\rm op}$ with the vector state of
$\widehat 1$ for left and right multiplication on $L^2(D)$. The latter
representation is continuous for the minimal norm since $D$ is
finite dimensional.
For the finitely many group elements in a given test, approximate
$E_Q(\lambda_g)$ in $L^2$ by elements of a common $D$. Orthogonal
projection then gives the same approximation by
$E_D(\lambda_g)=E_D(E_Q(\lambda_g))$. Since
$\tau(E_D(x)E_D(y))=\tau(E_D(x)y)$, taking the limit proves
\eqref{eq:scalar}.
\end{proof}

For the original $Q=A'\cap M$, Corollary~\ref{cor:basic} yields
\[
 \langle D(g,h)\zeta,\zeta\rangle
 =\tau(\lambda_h^*E_Q(\lambda_g))
 =\langle e_Q\delta_g,\delta_h\rangle .
\]
If Theorem~\ref{thm:geometry} holds, $D|_{\mathcal H_W}\prec\lambda_\Lambda$
as in Section~\ref{sec:end}. Testing this coefficient on finite sums
then proves \eqref{eq:scalar}. Proposition~\ref{prop:scalar} gives
amenability of $Q$, again contradicting its choice.

\Needspace{14\baselineskip}

\end{document}